\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{28e6205e232520880953e1f5760b96f9e78395f2db78575ec7799d8267d5ebb5}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\idx}[2]{[#1:#2]}
\newcommand{\idxz}[2]{[#1:#2]_0}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\restr}[2]{#1|_{#2}}
\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Co}{Co}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\nameop}{name}
\newcommand{\name}[3]{\nameop_{#1}(#2,#3)}
\newcommand{\shift}[1]{s_{#1}}
\newcommand{\Tmic}[4]{\mathcal T(#1,#2,#3,#4)}
\newcommand{\Mmic}[4]{\mathcal M(#1,#2,#3,#4)}
\newcommand{\hmeas}[2]{h_{#1}(#2)}
\newcommand{\htop}[2]{h^{\mathrm{top}}_{#1}(#2)}
\newcommand{\hcmeas}[2]{h^{\mathrm{coord}}_{#1}(#2)}
\newcommand{\hctop}[2]{h^{\mathrm{coord,top}}_{#1}(#2)}
\newcommand{\first}[1]{P_{#1}}
\newcommand{\rest}[2]{\rho_{#1,#2}}

\newcommand{\cord}{c_{\mathrm{ord}}}
\newcommand{\dig}{\mathfrak d}
\newcommand{\Kcl}[1]{\mathcal K_{#1}}
\newcommand{\Hb}{H_2}
\newcommand{\pos}[1]{e_{#1}}

\title{Prescribing sofic entropy sequences along normal \texorpdfstring{$p$}{p}-chains}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Prescribing sofic entropy sequences along normal $p$-chains}

\hypersetup{
  pdftitle={Prescribing sofic entropy sequences along normal p-chains},
  pdfauthor={Yifeng Li},
  pdfsubject={For every prime p we construct a finitely generated group with Kazhdan's property (T) and a free group of finite rank, each with a fixed automorphism tau. For every L > 0, each group admits a subshift over a finite alphabet with an invariant probability measure on it for which every sequence (a\_b) in [0,L], b >= 0, is realised by a single residual normal p-chain c: along the preimage of c under tau to the power p\textasciicircum b, both the measure and the topological sofic entropies equal a\_b. The construction uses a p-adic phase to display independent linear systems at prescribed densities. We also construct, on groups of both kinds, one essentially free Haar system over (F\_p)\textasciicircum N whose initial-coordinate entropies along residual normal p-chains take every value in [0,+infinity], with compatible finite-coordinate projections. An embedding theorem transports chains and suitable automorphisms to groups with property (T). The results are formalised in Lean 4.},
  pdfkeywords={sofic entropy, residual chains, normal subgroups of p-power index, Kazhdan's property (T), free groups, Haar measure, subshifts, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every prime $p$ we construct a finitely generated group with Kazhdan's property (T) and a free
group of finite rank, each with a fixed automorphism $\tau$. For every $L>0$, each group admits a
subshift over a finite alphabet with an invariant probability measure on it for which every sequence
$(a_b)_{b\ge0}$ in $[0,L]$ is realised by a single residual normal $p$-chain $c$: along
$(\tau^{p^b})^{-1}c$, both the measure and the topological sofic entropies equal $a_b$. The
construction uses a $p$-adic phase to display independent linear systems at prescribed densities. We
also construct, on groups of both kinds, one essentially free Haar system over $\F_p^{\N}$ whose
initial-coordinate entropies along residual normal $p$-chains take every value in $[0,+\infty]$, with
compatible finite-coordinate projections. An embedding theorem transports chains and suitable
automorphisms to groups with property (T). The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


A residual chain $c=(c_j)_{j\in\N}$ of normal subgroups of finite index of a group $G$
(\cref{def:chain}) gives the finite actions of $G$ on the quotients $G/c_j$, and sofic entropy along
$c$ counts the models of a system on these quotients. Bowen asks whether two sofic measure
entropies of one probability-preserving action along two sofic approximations must coincide when both
are positive \cite[Problem~1, p.~15]{Bowen}, and whether two topological sofic entropies of one action
by homeomorphisms that exceed $-\infty$ must coincide, together with the measure analogue
\cite[Question~10, p.~59]{Bowen}. Airey, Bowen and Lin construct a mixing action by homeomorphisms
with two different positive topological sofic entropies and ask for a probability-preserving action
with distinct nonnegative measure entropies \cite[Theorem~1.1 and Remark~2, p.~4]{ABL}. This paper
prescribes the values of the measure and topological entropies of \cref{def:entropies} along residual
chains whose indices are powers of a fixed prime $p$. For each prime it constructs two groups, fixed
before the entropy targets and the alphabet bound are chosen.

Throughout, $F_r$ is the free group on $\Fin r$, $r\in\N$, and for $\tau\in\Aut G$ the chain read at
$b\in\N$ is $(\tau^{p^b})^{-1}c=((\tau^{p^b})^{-1}(c_j))_{j\in\N}$.

\begin{theorem}\label{thm:sequences}
Let $p$ be a prime. There are a finitely generated group $G$ with property (T) and, separately,
$r\in\N$ such that for $\Gamma=G$ and for $\Gamma=F_r$ the following holds. There is $\tau\in\Aut\Gamma$
such that for every real $L>0$ there are $n\in\N$, a closed shift-invariant set
$X\subseteq(\Fin n)^\Gamma$ and a shift-invariant probability $\mu$ on $(\Fin n)^\Gamma$ with $\mu(X)=1$
such that for every $a\colon\N\to\R$ with $0\le a_b\le L$ for all $b$ there is a residual normal
$p$-chain $c$ of $\Gamma$ with
\[
\hmeas\mu{(\tau^{p^b})^{-1}c}=\htop X{(\tau^{p^b})^{-1}c}=a_b\qquad\text{for every }b\in\N.
\]
\end{theorem}

The first two readings are along $\tau^{-1}c$ and
$\tau^{-p}c$, which are again residual normal $p$-chains: with $a_0=0$ and $a_1=L$ the fixed system has
measure and topological entropy $0$ along one such chain and $L$ along another, and with $0<a_0<a_1$ it
has two distinct positive values of each. The value $0$ beside a positive value is the main
difficulty: to realise zero at some readings, the construction needs periodic models of
subexponential growth that retain the finite-dimensional distributions of the same law that is used at
the positive readings.
Let $p\in\N$, let $\Gamma$ be a group and let $\tau\in\Aut\Gamma$ have the property stated for $\tau$
in \cref{thm:sequences}. Then $\tau$ has infinite order, and if $p>0$, $\tau$ also has that property
with the chains $(\tau^{p^b-1})^{-1}c'$, which begin with $c'$ itself at $b=0$, in place of
$(\tau^{p^b})^{-1}c$: for a residual normal $p$-chain $c$, $c'=\tau^{-1}c$ is one, and
$(\tau^n)^{-1}(\tau^{-1}c)=(\tau^{n+1})^{-1}c$ for $n\in\N$.
For every group $\Gamma$ and $n\in\N$, a probability on $(\Fin n)^\Gamma$ exists only if $n>0$, since
evaluation at $1$ maps $(\Fin0)^\Gamma$ into the empty set $\Fin0$; so every $n$ in \cref{thm:sequences}
is positive.

The second result concerns Haar systems (\cref{def:haar-system}) over $\F_p^{\N}$, the
initial-coordinate entropies of \cref{def:coord-entropies} and the projections $\first K$ to the first
$K$ coordinates, with one chain for each set of indices.

\begin{theorem}\label{thm:haar}
Let $p$ be a prime. There are a finitely generated group $G$ with property (T) and, separately,
$r\in\N$ such that for $\Gamma=G$ and for $\Gamma=F_r$ there are an essentially free Haar system
$(X,\mu)$ of $\Gamma$ over $\F_p^{\N}$, $d\in\N$ with $d>0$ and $w\colon\N\to\R$ with $w_k>0$ for all
$k$, $w_k\to0$ and $w$ not summable, such that every $a\in[0,+\infty]$ equals $\sum_{k\in T}w_k$ for
some $T\subseteq\N$, for every $m\in\N$ with $m>0$ the pair $(\first{md}(X),(\first{md})_*\mu)$ is an
essentially free Haar system of $\Gamma$ over $\F_p^{\Fin(md)}$, and for every $T\subseteq\N$ there is
a residual normal $p$-chain $c$ of $\Gamma$ with
\[
\hcmeas\mu c=\hctop Xc=\sum_{k\in T}w_k\quad\text{and}\quad
\hmeas{(\first{md})_*\mu}c=\htop{\first{md}(X)}c=\sum_{k<m,\ k\in T}w_k\quad\text{for every }m\in\N.
\]
\end{theorem}

For every $p\in\N$ and every group $\Gamma$, the conclusion of \cref{thm:haar} for $\Gamma$ implies
for $\Gamma$ the conclusions of the following two theorems, which concern single values and one
projection at a time: take $T$ with $\sum_{k\in T}w_k=a$, and the system
$(\first{md}(X),(\first{md})_*\mu)$ for $m>0$.

\begin{theorem}\label{thm:range}
Let $p$ be a prime. There are a finitely generated group $G$ with property (T) and, separately,
$r\in\N$ such that for $\Gamma=G$ and for $\Gamma=F_r$ there is an essentially free Haar system
$(X,\mu)$ of $\Gamma$ over $\F_p^{\N}$ such that for every $a\in[0,+\infty]$ there is a residual normal
$p$-chain $c$ of $\Gamma$ with $\hcmeas\mu c=\hctop Xc=a$.
\end{theorem}

\begin{theorem}\label{thm:sums}
Let $p$ be a prime. There are a finitely generated group $G$ with property (T) and, separately,
$r\in\N$ such that for $\Gamma=G$ and for $\Gamma=F_r$ there are $d\in\N$ with $d>0$ and $w\colon\N\to\R$
with $w_k>0$ for all $k$, $w_k\to0$ and $w$ not summable, such that for every $m\in\N$ with $m>0$ there
is an essentially free Haar system $(X,\mu)$ of $\Gamma$ over $\F_p^{\Fin(md)}$ such that for every
$T\subseteq\N$ there is a residual normal $p$-chain $c$ of $\Gamma$ with
\[
\hmeas\mu c=\htop Xc=\sum_{k<m,\ k\in T}w_k .
\]
\end{theorem}

In \cref{thm:sums}, the selections $T=\{k:k<i\}$, $0\le i\le m$, give for every $m>0$ one system
that attains, as $\hmeas\mu c=\htop Xc$ along residual normal $p$-chains $c$, each of the values
$\sum_{k<i}w_k$, which increase strictly with $i$.
For every $p\in\N$, every group $\Gamma$ with the conclusion of \cref{thm:sums} and every $m\in\N$
there are $n\in\N$, an essentially free Haar system $(X,\mu)$ of $\Gamma$ over $\F_p^{\Fin n}$ and
pairwise distinct reals $v_U$, $U\subseteq\Fin m$, such that for every $U$ there is a residual normal
$p$-chain $c$ of $\Gamma$ with $\hmeas\mu c=\htop Xc=v_U$: for levels $k_0<k_1<\cdots$ with
$w_{k_{i+1}}\le w_{k_i}/3$ put $v_U=\sum_{i\in U}w_{k_i}$, and the least index in which $U$ and $U'$
differ separates $v_U$ and $v_{U'}$.
Since $w_k\to0$ and $w$ is not summable, the groups of \cref{thm:sums} also have, for all reals
$L,\epsilon>0$, an essentially free Haar system $(X,\mu)$ over some $\F_p^{\Fin n}$ such that every
$x\in[0,L]$ has a value $v$ with $x\le v<x+\epsilon$ and $\hmeas\mu c=\htop Xc=v$ along a residual
normal $p$-chain $c$.
For each prime $p$ there are one finitely generated group $G$ with property (T) and one $r\in\N$ such
that for $\Gamma=G$ and for $\Gamma=F_r$ the conclusions of
\cref{thm:sequences,thm:haar,thm:range,thm:sums} all hold, with separate systems: the proofs in
\cref{sec:haar,sec:digits} use the two groups constructed in \cref{sec:hosts}.

For a finitely generated group, an embedding into a finitely generated group with property (T)
under which every residual normal $p$-chain is the restriction of one of the larger group, with the
image separated, is \cite[Theorem~1.1, p.~2]{LiRanks}, built from a finitely generated subgroup $P$
of a wreath product with $\Z$ and the augmentation kernel of $\mathrm{EL}_3(\F_p[P])$ \cite[\S\S3.4--3.5, pp.~11--15]{LiRanks}; the
following theorem adds the extension of automorphisms that move each generator to a conjugate.

\begin{theorem}\label{thm:extension}
Let $p$ be a prime, $F$ a group and $S\subseteq F$ a finite set generating $F$. There are a finitely
generated group $G$ with property (T) and an injective homomorphism $\iota\colon F\to G$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every $\tau\in\Aut F$ such that for every $s\in S$ there is $k\in F$ with $\tau(s)=ksk^{-1}$,
there is $\sigma\in\Aut G$ with $\sigma(\iota(f))=\iota(\tau(f))$ for all $f\in F$;
\item for every residual normal $p$-chain $c$ of $F$ there is a residual normal $p$-chain $c'$ of $G$ with
$\iota^{-1}(c'_j)=c_j$ for all $j$ and $\bigcap_j(\iota(F)\vee c'_j)=\iota(F)$.
\end{enumerate}
\end{theorem}

The two conclusions persist along powers. Let $p\in\N$, let $\iota\colon F\to G$ be a homomorphism,
$\tau\in\Aut F$ and $\sigma\in\Aut G$ with $\sigma\iota=\iota\tau$, and let $c$, $c'$ be residual normal
$p$-chains of $F$, $G$ with $\iota^{-1}(c'_j)=c_j$ for all $j$ and
$\bigcap_j(\iota(F)\vee c'_j)=\iota(F)$. Then for every $m\in\N$ the chains $(\tau^m)^{-1}c$ and
$(\sigma^m)^{-1}c'$ are residual normal $p$-chains with
$\iota^{-1}\bigl((\sigma^m)^{-1}(c'_j)\bigr)=(\tau^m)^{-1}(c_j)$ for all $j$ and
$\bigcap_j\bigl(\iota(F)\vee(\sigma^m)^{-1}(c'_j)\bigr)=\iota(F)$: preimages under automorphisms
preserve residuality and indices, $\sigma^m\iota=\iota\tau^m$, and $(\sigma^m)^{-1}(\iota(F))=\iota(F)$,
so the preimage under $\sigma^m$ commutes with the join with $\iota(F)$ and with the intersection.

\paragraph{Comparison.} Blanchi constructs, on one finitely generated residually finite group,
essentially free actions with spectral gap whose sofic measure entropies along transitive
approximations take every value in $\{-\infty\}\cup[0,+\infty]$, and on a finite alphabet every value in
$[0,L]$ \cite[Theorem~1, pp.~1--2]{Blanchi}, and realises every pair of values by one approximation and
its twist under an involutive automorphism, for every $L>0$ also every pair in
$(\{-\infty\}\cup[0,L])^2$ on a finite alphabet \cite[Theorem~2, p.~2]{Blanchi}; there the
approximations are not required to come from normal chains. For a fixed prime $p$, an essentially
free action with spectral gap of one finitely presented group on a compact abelian group of exponent
$p$ has every $t\in[0,+\infty]$ as Haar and topological entropy along residual normal chains with
solvable finite quotients, on a finite alphabet for a bounded interval, where the closed subgroup is
the closure of the union of periodic solution spaces, fixed before the target (line~17), uniform
periodic points of distinct cosets are compared with Haar measure by a variance bound (line~43), and
countable products are bounded below through longer finite segments and projection (line~53)
\cite[\texttt{Entropy.md}, lines~3, 17, 43 and~53]{MPE}. The work closest to this one is that of Wu
and Peng. At $p=2$ they realise every list in $[a,+\infty]$, $a>0$, indexed by a free group of rank two
acting by automorphisms on a fixed group, by both entropies on the markings of one residual normal
$2$-chain \cite[Theorem~2, p.~2]{WP}; every list in $[0,+\infty]$ for one Haar action of $F_{16257}$ on
a compact abelian group of exponent two \cite[Theorem~5, p.~3]{WP}; positive and zero entropy for one
finite-alphabet linear Haar shift of $F_{3969}$ on a residual normal $2$-chain and a refinement
\cite[Theorem~3(ii), p.~3]{WP}; arbitrary values in $[a,b]$, $0<a<b$, at the markings $u^{2^j}$,
$j\ge1$, of a free generator $u$, for one finite-alphabet system on one chain
\cite[Proposition~9.1, p.~21]{WP}; and finite sums of selected rates from independent products of
coset systems \cite[\S10.4, pp.~24--25]{WP}. Their proofs choose, for automorphisms changing the
marking, a normal $2$-chain whose nullity rates are prescribed indicators of closed sets of markings
\cite[\S\S6.2--6.5, pp.~14--17]{WP}, code bounded intervals on a finite alphabet with a separate
marker of positive entropy \cite[\S7.3, pp.~18--19]{WP}, and place independent Haar shifts with
positive and with vanishing rates on separated cosets of free factors, under one Haar law whose finite
prefixes and their projections attain the upper bounds \cite[\S\S10.1--10.4, pp.~22--25]{WP}.
Independent congruence depths, with nullity sequences along the orbit of an injective endomorphism of
a free group, are in \cite[\texttt{FreeLift.md}, lines~3--9 and 30--34]{MPF} and
\cite[Theorem~4.1, pp.~12--13, and Corollary~4.4, p.~15]{Ganz}. \Cref{thm:sequences} gives a
finite-alphabet prescription including zero, with equality of measure and topological entropy at
every reading, for all primes and on both free and Kazhdan groups. \Cref{thm:haar} gives Haar
prescriptions of every value in $[0,+\infty]$, with all finite-coordinate projections, for every prime
on a Kazhdan group and on a free group. \Cref{thm:extension} provides the automorphism extension used for the Kazhdan host.

The value $0$ is obtained, beside a fixed positive rate $c_*$ at depth $0$ (\cref{sec:digits}), at
positions whose depth along the
chain tends to infinity. At such a position the periodic model spaces have normalised logarithmic
size tending to zero while retaining every fixed finite restriction of the prescribed linear factor
(\cref{lem:matching-rates}); separation of cosets then supplies the joint empirical law.

\paragraph{The fixed law and the two counts.} To display countably many independent factors with a
finite alphabet, each factor is assigned a class of phases and its data are exposed only on that
class: in \cref{prop:marker-system} each site shows a symbol read from a phase in the ring $\Zp$ of
$p$-adic integers and the block of the class of that phase, a class $(m,l)$ being the set of
phases congruent to $lQ^m$ modulo $Q^{m+1}$, $Q=p^2$. The upper count (\cref{sec:upper}) recovers the phase modulo $Q^J$ from the
symbols of a legal word at $Q^J$ consecutive translates (\cref{lem:decoding}) and pays only for the
support a class makes visible; this topological count of the masked data bounds both entropies on
the same finite alphabet for zero and for positive targets. The lower count (\cref{sec:lower})
compares random models with the fixed law, fixes the phases and counts whole visible orbits. Both
give a class the coefficient $Q^{-m-1}$ (\cref{prop:weighted}), and \cref{sec:digits} chooses the
rates $c_*$ or $0$ by the base-$Q$ digits of $a_b/c_*$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0175}{\texttt{B0175}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of
\cite{clarelab2026math} and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0061/lean}{\texttt{papers/P0061/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Names on quotients and projected counts}\label{sec:defs}


We write $\N=\{0,1,\dots\}$, $\Fin n=\{0,\dots,n-1\}$ and $\F_p=\Z/p\Z$ for $p\in\N$. The groups in the statements of \cref{sec:intro} and the Hilbert spaces
in \cref{def:property-t} belong to one fixed universe of sets; the definitions of this section apply
to groups and alphabets of any universe. Spaces of maps $G\to A$ carry the product topology and the product
$\sigma$-algebra, with $\Fin n$ and $\F_p$ discrete. For a measure $\mu$ and a possibly nonmeasurable set $S$,
$\mu(S)$ denotes the outer measure of $S$ associated with $\mu$. We use the ordinary cardinal index
$\idx GN$ in statements about finiteness and infinitude. In numerical expressions we write $\idxz GN$
for the index if finite and zero otherwise. We omit the subscript whenever finiteness is understood.
In numerical counts $\#S$ has the analogous convention: it is the number of elements of $S$ if $S$ is
finite and $0$ otherwise. Logarithms are natural; $\log\#S$ is taken in $[-\infty,+\infty]$ with
$\log0=-\infty$, and a quotient by an index $0$ is $0$. For
$g\in G$ and $x\colon G\to A$ the shift is $(\shift gx)(h)=x(g^{-1}h)$. A set $X\subseteq A^G$ is
shift-invariant if $\shift gx\in X$ for all $g\in G$ and $x\in X$, and a measure $\mu$ on $A^G$ is
shift-invariant if $(\shift g)_*\mu=\mu$ for all $g$. For a homomorphism $f\colon G\to G'$ and
subgroups $c_j\le G'$ we write $f^{-1}c$ for the sequence $(f^{-1}(c_j))_{j\in\N}$.

\begin{definition}[Property (T)]\label{def:property-t}
A group $G$ has property (T) if there are a finite set $Q\subseteq G$ and a real $\kappa>0$ such
that for every complete complex inner product space $\mathcal H$, every homomorphism $\pi$ from $G$
to the group of linear isometric automorphisms of $\mathcal H$ and every $\xi\in\mathcal H$ with
$\nrm\xi=1$ and $\nrm{\pi(q)\xi-\xi}<\kappa$ for all $q\in Q$, there is $\eta\in\mathcal H$ with
$\eta\ne0$ and $\pi(g)\eta=\eta$ for all $g\in G$.
\end{definition}

\begin{definition}[Residual normal $p$-chains]\label{def:chain}
A residual chain of a group $G$ is a sequence $c=(c_j)_{j\in\N}$ of normal subgroups of finite index
of $G$ with $c_{j'}\le c_j$ whenever $j\le j'$ and $\bigcap_jc_j=\{1\}$. It is a residual normal
$p$-chain if moreover for every $j$ there is $e\in\N$ with $\idx G{c_j}=p^e$.
\end{definition}

A sequence $c=(c_j)_{j\in\N}$ of subgroups of $G$ separates a subgroup $H$ if for every $g\in G\setminus H$ there is $j_0$
with $g\notin H\vee c_j=\langle H,c_j\rangle$ for all $j\ge j_0$.

\begin{definition}[Haar systems]\label{def:haar-system}
Let $p\in\N$, $G$ a group and $I$ a set. A Haar system of $G$ over $\F_p^I$ is a pair
$(X,\mu)$ of a closed shift-invariant additive subgroup $X$ of $(\F_p^I)^G$ and a probability
measure $\mu$ on $(\F_p^I)^G$ with $\mu(X)=1$ and $(x\mapsto x+y)_*\mu=\mu$ for every $y\in X$. It is
essentially free if $\mu\{x:\shift gx=x\}=0$ for every $g\in G$ with $g\ne1$.
\end{definition}

If $p$ is prime and $G$ and $I$ are countable, every Haar system $(X,\mu)$ of $G$ over $\F_p^I$ has
$(\shift g)_*\mu=\mu$ for every $g\in G$: the shift $\shift g$ is a measurable additive bijection with
inverse $\shift{g^{-1}}$, both map the measurable set $X$ into itself, so $(\shift g)_*\mu$ is a
probability with the properties that determine $\mu$ by (H2) after \cref{lem:standard-facts}; and
$rx\in X$ for $r\in\F_p$ and $x\in X$, as a scalar acts as a repeated sum.

Let $N\le G$; the group $G$ acts on $G/N$ on the left. For a finite set
$W\subseteq G$, a map $\phi\colon G/N\to A$ and $v\in G/N$, the $W$-name of $\phi$ at $v$ is
$\name W\phi v\colon W\to A$, $w\mapsto\phi(w^{-1}v)$, and for $x\in A^G$ we write
$\restr xW\colon W\to A$ for the restriction.

\begin{definition}[Models]\label{def:models}
Let $N\le G$, let $W\subseteq G$ be finite and $\delta\in\R$. For $X\subseteq A^G$, the set
$\Tmic XNW\delta$ consists of the maps $\phi\colon G/N\to A$ such that
\[
\#\{v\in G/N:\name W\phi v\ne\restr xW\text{ for every }x\in X\}\le\delta\,\idxz GN .
\]
For a measurable space $A$ and a measure $\mu$ on $A^G$, the set $\Mmic\mu NW\delta$ consists of the
maps $\phi\colon G/N\to A$ such that
\[
\sum_{\omega\colon W\to A}\biggl|\frac{\#\{v\in G/N:\name W\phi v=\omega\}}{\idxz GN}
-\mu\{x:\restr xW=\omega\}\biggr|\le\delta ,
\]
where $\mu\{x:\restr xW=\omega\}$ is replaced by $0$ when it is infinite, and the sum is the sum of the family if only finitely many of its terms are
nonzero and $0$ otherwise.
\end{definition}

\begin{definition}[Sofic entropies]\label{def:entropies}
Let $c=(c_j)_{j\in\N}$ be a sequence of subgroups of $G$. The sofic topological
entropy of $X\subseteq A^G$ along $c$ is
\[
\htop Xc=\inf_{W}\ \inf_{\delta>0}\ \limsup_{j\to\infty}
\frac{\log\#\Tmic X{c_j}W\delta}{\idxz G{c_j}}\in[-\infty,+\infty],
\]
and for a measurable space $A$ and a measure $\mu$ on $A^G$ the sofic measure entropy $\hmeas\mu c$
of $\mu$ along $c$ is defined by the same formula with $\Mmic\mu{c_j}W\delta$ in place of
$\Tmic X{c_j}W\delta$. Here $W$ ranges over all finite subsets of $G$, the empty set included.
\end{definition}

For $K\le K'$ in $\N$ let $\first K\colon(A^{\N})^G\to(A^{\Fin K})^G$, $(\first Kx)(g)(i)=x(g)(i)$,
and let $\rest K{K'}$ send a map $\phi\colon V\to A^{\Fin{K'}}$ to $v\mapsto\restr{\phi(v)}{\Fin K}$.

\begin{definition}[Initial-coordinate entropies]\label{def:coord-entropies}
Let $c=(c_j)_{j\in\N}$ be a sequence of subgroups of $G$. For $X\subseteq(A^{\N})^G$,
\[
\hctop Xc=\sup_{K\in\N}\ \inf_{K'\ge K}\ \inf_W\ \inf_{\delta>0}\ \limsup_{j\to\infty}
\frac{\log\#\rest K{K'}\bigl(\Tmic{\first{K'}(X)}{c_j}W\delta\bigr)}{\idxz G{c_j}},
\]
and for a measurable space $A$ and a measure $\mu$ on $(A^{\N})^G$, $\hcmeas\mu c$ is defined by the
same formula with $\Mmic{(\first{K'})_*\mu}{c_j}W\delta$ in place of
$\Tmic{\first{K'}(X)}{c_j}W\delta$.
\end{definition}

\subsection{Orbit names and joint tests}\label{sec:counts}


Periodic points compute the topological entropy of
algebraic subshifts of finite type in \cite[Theorem 4.6]{GS}; coinduction along separating chains is
treated in \cite[Theorem 1.3]{LiCo}.

Let $L,N\le G$. For $Y\subseteq A^L$ let
$\Co_LY=\{x\in A^G:(l\mapsto x(gl))\in Y\ \forall g\}$ and $Y_N=\{y\in Y:y(ml)=y(l)\ \forall l\in L,
m\in L\cap N\}$; $Y$ is invariant if $(l\mapsto y(l_0l))\in Y$ for $y\in Y$, $l_0\in L$. The exact
models $\mathcal E_N(X)$ of $X\subseteq A^G$ are the $\phi\colon G/N\to A$ with
$(h\mapsto\phi(h^{-1}v))\in X$ for all $v$. Fix a representative $r(a)$ of each $a\in G/L$; for $w\in G$
put $r(w)=r(wL)$ and $\ell(w)=r(w)^{-1}w\in L$. For finite $W\subseteq G$ and $S\subseteq A^L$,
$\mathrm{Pat}_W(S)$ is the set of $\pi\colon W\to A$ such that $\pi(w)=n_{wL}(\ell(w))$ for some
$n_\kappa\in S$, $\kappa\in G/L$.

\begin{lemma}\label{lem:orbit-names}
Let $N$ be normal, $W\subseteq G$ finite and $o$ the number of $L$-orbits in $G/N$.
\begin{enumerate}[label=(\alph*)]
\item Let $Y\subseteq A^L$ be invariant and $v_O$ a fixed representative of each $L$-orbit $O$. Then
$\phi\mapsto(O\mapsto(l\mapsto\phi(l^{-1}v_O)))$ is a bijection from $\mathcal E_N(\Co_LY)$ onto the
maps from the set of $L$-orbits to $Y_N$. If $G/N$ is finite, $\#\mathcal E_N(\Co_LY)=(\#Y_N)^o$.
\item Every $L$-orbit $O$ in $G/N$ has $\#O=\idxz L{L\cap N}$; if $G/N$ is finite,
$o\,\idx L{L\cap N}=\idx GN$.
\item If $g^{-1}g'\notin L\vee N$, then $lg^{-1}v\ne g'^{-1}v$ for $l\in L$, $v\in G/N$. If
$c_j\le G$ and every $g\notin L$ lies outside $L\vee c_j$ for all large $j$, then for every finite
$t\subseteq G/L$, for all large $j$, $r(a)^{-1}r(b)\notin L\vee c_j$ for $a\ne b$ in $t$. If moreover
the $c_j$ are normal with each $G/c_j$ finite, and $G/L$ is infinite, the number of $L$-orbits in
$G/c_j$ tends to infinity.
\item For invariant $S\subseteq A^L$, $\{\restr xW:x\in\Co_LS\}=\mathrm{Pat}_W(S)$. If a finite
$F\subseteq L$ contains all $\ell(w)$, $w\in W$, and $S,T\subseteq A^L$ have the same restrictions to
$F$, then $\mathrm{Pat}_W(S)=\mathrm{Pat}_W(T)$.
\item Let $A$ be an abelian group, $C\le A^L$ an invariant subgroup with $C_N=C$, and let
$v_i\in G/N$, $i\in J$, be such that $l\,r(w)^{-1}v_i=r(w')^{-1}v_{i'}$ with $l\in L$, $w,w'\in W$
implies $i=i'$ and $wL=w'L$. Then $\phi\mapsto((i,w)\mapsto\phi(w^{-1}v_i))$ maps
$\mathcal E_N(\Co_LC)$ onto $\{\pi:\pi(i,\cdot)\in\mathrm{Pat}_W(C)\ \forall i\in J\}$.
\item If $G/N$ is finite, at most $\idx GN\,\card W^2\,\idx L{L\cap N}$ pairs $(v,v')$ satisfy
$l\,r(w)^{-1}v=r(w')^{-1}v'$ for some $l\in L$, $w,w'\in W$.
\end{enumerate}
\end{lemma}

\begin{proof}
By normality $L\cap N$ is the stabiliser in $L$ of every point of $G/N$, which gives (b) and the
periodicity of the orbit names in (a). The inverse in (a) is $f\mapsto(v\mapsto f(Lv)(l_v))$ with
$l_v\in L$ and $l_vv=v_{Lv}$. Two choices of $l_v$ differ on the left by an element of $L\cap N$, so
the periodicity condition defining $Y_N$ gives the same value.

(c) If $lg^{-1}v=g'^{-1}v$, then $g'lg^{-1}$ fixes $v$, so $g'lg^{-1}\in N$, and by normality
$g^{-1}g'l=g^{-1}(g'lg^{-1})g\in N$; hence $g^{-1}g'\in Nl^{-1}\subseteq L\vee N$. For the second
assertion apply the hypothesis to the finitely many elements $r(a)^{-1}r(b)\notin L$, $a\ne b$ in $t$.
For the third, the first two make the points $r(a)^{-1}c_j$, $a\in t$, lie in distinct $L$-orbits of
$G/c_j$ for large $j$, and $t$ may have any size since $G/L$ is infinite.

(d) For $x\in\Co_LS$ take $n_\kappa=(l\mapsto x(r(\kappa)l))$. Conversely $x(g)=n_{gL}(\ell(g))$
lies in $\Co_LS$, since $\ell(gl)=\ell(g)l$ makes $l\mapsto x(gl)$ a translate of $n_{gL}$. For the
second assertion exchange each $n_\kappa\in S$ for a $t_\kappa\in T$ agreeing on $F$.

(e) As $w^{-1}v_i=\ell(w)^{-1}r(w)^{-1}v_i$, $\phi(w^{-1}v_i)$ is the orbit name
$l\mapsto\phi(l^{-1}u)$ at $u=r(w)^{-1}v_i$ evaluated at $\ell(w)$, and orbit names of exact models
lie in $C$. Conversely, given $n_{i,\kappa}\in C$ for $\kappa\in\{wL:w\in W\}$, the points
$u_{i,\kappa}=r(\kappa)^{-1}v_i$ lie in distinct $L$-orbits. Put $l\mapsto n_{i,\kappa}(l_u^{-1}l)$
on the orbit of $u=u_{i,\kappa}$, with $l_uu$ the fixed representative of this orbit; this lies in $C=C_N$, as
$l_u^{-1}(L\cap N)l_u\subseteq N$. Put $0$ on the other orbits and apply the bijection of (a).
If $(v,v')$ lies outside the set of (f) and $r(w)^{-1}r(w')\notin L\vee N$ for $w,w'\in W$ with
$wL\ne w'L$, then (c) gives the hypothesis for $J=\{1,2\}$, $v_1=v$, $v_2=v'$, and the image is
$\mathrm{Pat}_W(C)^2$.

(f) Given $v,w,w'$, $v'=r(w')u$ with $u$ in the orbit of $r(w)^{-1}v$, which has
$\idx L{L\cap N}$ elements by (b).
\end{proof}

\begin{lemma}\label{lem:residual-counts}
Let $V$ be a finite set, $n=\#V$ and $0<\delta\le1/2$.
\begin{enumerate}[label=(\alph*)]
\item At most $e^{n\Hb(\delta)}$ subsets of $V$ have at most $\delta n$ elements, where
$\Hb(t)=-t\log t-(1-t)\log(1-t)$ with $0\log0=0$.
\item Let $f\colon M\to Q^V$ be additive, $M$ and $Q$ abelian groups, $Q$ finite, and $S,K\subseteq M$
finite with $\ker f\subseteq K$ and $\#\{v:f(\phi)(v)\ne0\}\le\delta n$ for $\phi\in S$. Then
$\#S\le e^{n\Hb(\delta)}(\#Q)^{\lfloor\delta n\rfloor}\#K$.
\item Let $\iota$ be finite and, for $i\in\iota$, $p_i\colon A\to B_i$ additive between finite abelian
groups with $\bigcap_i\ker p_i=0$, $W_i\subseteq L_i\le G$ with $W_i$ finite, $P_i\le B_i^{W_i}$,
$Z_i=\{y\in B_i^{L_i}:(w\mapsto y(lw))\in P_i\ \forall l\in L_i\}$, and $\mathcal W_i(N)$ the set of
$\phi\colon G/N\to B_i$ with $(w\mapsto\phi(w^{-1}v))\in P_i$ for all $v$. Then $Z_i$ is invariant
and $\mathcal W_i(N)=\mathcal E_N(\Co_{L_i}Z_i)$ for all $N\le G$. If $p_i\circ x\in\Co_{L_i}Z_i$ for
all $x\in X\subseteq A^G$ and $i$, each $G/c_j$ is finite and
$\log\#\mathcal W_i(c_j)/\idx G{c_j}\to\gamma_i\in\R$ for every $i$, then $\htop Xc\le\sum_i\gamma_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A set of size $k\le\delta n$ has weight $\delta^k(1-\delta)^{n-k}\ge e^{-n\Hb(\delta)}$, as
$\log\delta\le\log(1-\delta)$; the weights sum to $1$. (b) Subtracting a point injects each fibre of
$f$ on $S$ into $K$; an element of $f(S)$ is fixed by its support, counted by (a), and at most
$(\#Q)^{\lfloor\delta n\rfloor}$ values. (c) Let $W=\bigcup_iW_i$ and $\rho(\phi)(v)_i$ the class of
$w\mapsto p_i\phi(w^{-1}v)$ in $Q=\prod_i(B_i^{W_i}/P_i)$. On $\Tmic X{c_j}W\delta$, $\rho(\phi)$
vanishes wherever the $W$-name is a restriction of $X$, and $\ker\rho$ embeds into
$\prod_i\mathcal W_i(c_j)$, whose factors contain $0$. By (b) the normalised logarithm is at most
$\Hb(\delta)+\delta\log\#Q+\sum_i\log\#\mathcal W_i(c_j)/\idx G{c_j}$; take the $\limsup$ and let $\delta\to0$.
\end{proof}

\begin{lemma}\label{lem:standard-facts}
Let $A$ be finite with measurable points and $\mu$ a probability on $A^G$, or on $(A^\N)^G$, with
$\mu(X)=1$, and let each $G/c_j$ be finite. Then $\hmeas\mu c\le\htop Xc$, respectively
$\hcmeas\mu c\le\hctop Xc$.
\end{lemma}

\begin{proof}
Let $W\subseteq G$ be finite. A cylinder $\{x:\restr xW=\pi\}$ such that $\pi$ is the restriction of
no point of $X$ is measurable and disjoint from $X$, hence has measure zero. For
$\phi\colon G/c_j\to A$, the proportion of $v$ whose $W$-name is not a restriction of a point of $X$ is
the sum over these $\pi$ of the frequencies of $\pi$ among the $W$-names of $\phi$, so it is at most
the discrepancy of $\phi$. Thus measure models are topological models with the same window and
tolerance, and taking images under projections, extrema and limits gives both assertions.
\end{proof}

\paragraph{Haar measures.}
We use four facts on an abelian group $\Omega$ with a $\sigma$-algebra.
\begin{enumerate}[label=(H\arabic*)]
\item If $\Omega$ is a compact abelian topological group with its Borel $\sigma$-algebra and
$X\le\Omega$ is closed, some probability $\mu$ has $\mu(X)=1$ and $(x\mapsto x+y)_*\mu=\mu$ for
$y\in X$.
\item If addition $\Omega\times\Omega\to\Omega$ is measurable and $X\le\Omega$ is measurable, two
probabilities with the properties of (H1) are equal.
\item Let translations of $\Omega$ be measurable, $X\le\Omega$ and $\mu$ a probability with
$(x\mapsto x+y)_*\mu=\mu$ for $y\in X$. If $\mu(X)=1$ and $\rho\colon\Omega\to Q$ is additive with $Q$
a finite abelian group and measurable fibres, then $\mu(\rho^{-1}(q))=1/\#\rho(X)$ for $q\in\rho(X)$.
\item For $\Omega$, $X$ and $\mu$ as in (H3), whether or not $\mu(X)=1$, a measurable subgroup $H$
with $\idx X{H\cap X}$ infinite has $\mu(H)=0$.
\end{enumerate}

\needspace{8\baselineskip}
\begin{lemma}\label{lem:second-moment}
Let $E,V$ be finite and $D\subseteq V\times V$; a real quotient with denominator zero is zero.
\begin{enumerate}[label=(\alph*)]
\item Let $\mathrm{pat}_v\colon E\to P$ for $v\in V$, $\pi\in P$, $a_v=\#\{e:\mathrm{pat}_v(e)=\pi\}$
and $s(e)=\#\{v:\mathrm{pat}_v(e)=\pi\}$. If
$\#\{e:\mathrm{pat}_v(e)=\mathrm{pat}_{v'}(e)=\pi\}\,\#E=a_va_{v'}$ for $(v,v')\notin D$, then
$\sum_e(s(e)-\sum_va_v/\#E)^2\le\#E\,\#D$.
\item Let $E$ be an abelian group, $Q\ne\emptyset$ a finite set, $t\colon Q\times E\to\R$,
$m\colon Q\to\R$, $n,\delta>0$ and $\beta\in\R$ with $\sum_e(t(q,e)-nm(q))^2\le\beta$ for all $q$.
Then $\#\{e:\sum_q\abs{t(q,e)/n-m(q)}>\delta\}\,(n\delta)^2\le(\#Q)^3\beta$.
\item Let $E$ and $Q$ be abelian groups with $Q$ finite, $V\ne\emptyset$, $\psi_v\colon E\to Q$
additive for $v\in V$ and $R\subseteq Q$ with $\psi_v(E)=R$ for all $v$ and
$(\psi_v,\psi_{v'})(E)=R\times R$ for $(v,v')\notin D$; let $m(q)=1/\#R$ for $q\in R$ and $m(q)=0$
otherwise. Then for $\delta>0$
\[
\#\Bigl\{e:\sum_{q\in Q}\Bigl\lvert\frac{\#\{v:\psi_v(e)=q\}}{\#V}-m(q)\Bigr\rvert>\delta\Bigr\}
\,(\#V\delta)^2\le(\#Q)^3\,\#E\,\#D.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $E=\emptyset$, both sides are zero. Otherwise expand the square: $\sum_es(e)=\sum_va_v$, and
the joint counts in $\sum_es(e)^2$ equal $a_va_{v'}/\#E$ off $D$ and are at most $\#E$ on $D$.
(b) If the sum exceeds $\delta$, some $q$ has $\abs{t(q,e)-nm(q)}>n\delta/\#Q$; Chebyshev's bound
counts these $e$ for each $q$, and there are $\#Q$ values of $q$.
(c) Fibres of additive maps are translates of the kernel, so $\#\{e:\psi_v(e)=q\}=\#E\,m(q)$ and,
for $(v,v')\notin D$, $\#\{e:\psi_v(e)=\psi_{v'}(e)=q\}=\#E\,m(q)^2$. By (a) with
$\mathrm{pat}_v=\psi_v$ and $\pi=q$,
$\sum_e(\#\{v:\psi_v(e)=q\}-\#V\,m(q))^2\le\#E\,\#D$ for every $q$, and (b) with $n=\#V$ and
$\beta=\#E\,\#D$ gives the bound.
\end{proof}

If $f\colon E\to Q$ is additive between abelian groups with $E$ finite, $S\subseteq E$ and
$\#E\le2\#S$, then $\#f(E)\le2\#f(S)$: the fibres of $f$ are translates of its kernel, so
$\#S\le\#\ker f\,\#f(S)$ and $\#\ker f\,\#f(E)=\#E$.

\section{Prescribed depths and separation of cosets}\label{sec:chains}


We fix a prime $p$, a power $h=p^e$ with $h>2p$, a field $k$ with $q=h^2$
elements and the trace $\tr\colon k\to\F_p\subseteq k$. Let $B=U*V$ be the free product of two copies
$U,V$ of the additive group of $k$, with inclusions $u_1,u_2$, and let $H$ be the kernel of the map
$B\to U\times V$ that is the identity on both factors. Let $N_m$ be the kernel of the homomorphism
$M\colon B\to\mathrm{SL}_2(k[z])$,
\[
M(u_1(t'))=\begin{pmatrix}1&t'^hz\\0&1\end{pmatrix},\qquad
M(u_2(t'))=\begin{pmatrix}1&0\\t'z&1\end{pmatrix},
\]
followed by reduction modulo $z^m$, and $K_i=\pi^{-1}(N_i)$, where $\pi\colon B\to B$ applies $\tr$ in
both factors. For $N\trianglelefteq B$ the grid functions on $B/N$ are the maps $\phi\colon B/N\to k$
such that $t'\mapsto\phi(gu_a(t'))$ is a polynomial function of degree at most $2h$ for all $g$ and
$a=1,2$; they form a $k$-space $\mathrm{Sol}(N)$. For $N\trianglelefteq B$ of finite index put
$\nu(N)=\dim_k\mathrm{Sol}(N)/\idx H{H\cap N}$. We only use $\nu$ at such subgroups.
For $N\le B$ let $C(N)$ be the set of grid functions $f$ on $B$ with $f(ng)=f(g)$ for $n\in N$, $g\in B$. This grid,
with $N_m$ and $K_i$, is that of \cite{Grid}, where one matrix has normalised nullity limits at least $1$,
equal to $0$ and arbitrarily small and positive along residual chains of $p$-power index, and where
the kernel of such a matrix over $\F_p$ on tuples of functions from the free group to $\F_p$, a
compact group with an action of the free group, has topological sofic entropy $0$ along one chain and different positive values along
others \cite[Theorem~1.2, p.~1, and \S6, p.~9]{Grid}; we use the estimates of its library. Pair kernels in an indexed free product
appear in \cite[Lemma~4.2]{Ganz}, and depth functions on $U*V*S$ in \cite[Theorem~4.1]{Ganz} and
\cite[lines~30--34, with the proof in lines~42--60]{MPF}, there for normalised nullities of transported matrices.

\begin{lemma}[Periodic counts]\label{lem:periodic-counts}
\begin{enumerate}
\item[(a)] For every $N\trianglelefteq B$ of finite index with $N\le H$,
$\log\#C(N)/\idx BN=(\log q)\,\nu(N)/q^2$.
\item[(b)] For all $i,m\in\N$,
$1/\idx B{K_i}\le\nu(N_{m+2}\cap K_i)\le q^2/\idx B{K_i}$, the sequence
$m\mapsto\nu(N_{m+2}\cap K_i)$ is nonincreasing, and it converges to a real number $\lambda_i$ with
$1/\idx B{K_i}\le\lambda_i\le q^2/\idx B{K_i}$.
\item[(c)] If $b,m\colon\N\to\N$ satisfy $b_j\to\infty$ and $m_j\ge2$ for all $j$, then
$\nu(N_{m_j}\cap K_{b_j})\to0$.
\item[(d)] $H$ is free of rank $(q-1)^2$, and $(q-1)^2\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An $N$-periodic grid function descends to $B/N$, so $\#C(N)=q^{\dim\mathrm{Sol}(N)}$, and
$\idx BN=\idx HN\,q^2$. (b) Pullback along $B/(N_{m+2}\cap K_i)\to B/N_{m+2}$ is injective,
$\nu(N_{m+2})\ge1$ and $\idx H{N_{m+2}\cap K_i}\le\idx H{N_{m+2}}\idx B{K_i}$. The upper bound and the
monotonicity of $\nu$ under refinement of $p$-power relative index inside $H$ hold as well, so the
sequence converges within the bounds. The estimate $\nu(N_{m+2})\ge1$ is \cite[Proposition~5.1, p.~6]{Grid}, the
upper bound \cite[Proposition~4.1, p.~6]{Grid} and the monotonicity \cite[Lemma~3.2, p.~6]{Grid}; the
estimates used are those of its Lean library shipped in the batch. (c) Squeeze, using $\idx B{K_i}\to\infty$. (d) $H$ is free on the $(q-1)^2$ commutators
$u_1(x)u_2(y)u_1(-x)u_2(-y)$, $x,y\in k\setminus\{0\}$, and $q=h^2\ge25$.
\end{proof}

Let $E$ be the free group on $a,t$, $D=B*E$, and $\beta\colon D\to B$, $\eta\colon D\to E$ the
retractions. For $s\in E$ let $\pos s\colon B\to D$ fix $u_1(t')$ and send $u_2(t')$ to
$su_2(t')s^{-1}$; let $r\colon E\to E$ fix $a$ and kill $t$. By \cref{lem:periodic-counts}(d), $H$ is free
of rank $(q-1)^2\ge2$; fix such a basis, let $u\colon E\to H$ send $a,t$ to its first two elements, and
put $A_j=A'_j\cap r^{-1}(A'_j)$ with $A'_j=u^{-1}(N_{j+2})$. For $\delta\colon E\to\N\cup\{\infty\}$,
$j\in\N$ and $s\in E$ let $b_j(s)$ be the largest $i\le j$ with $i\le\delta(sx)$ for all $x\in A_j$.

\begin{proposition}[Depth chain]\label{prop:depth-chain}
\begin{enumerate}
\item[(a)] $A$ is a residual normal $p$-chain of $E$, $r(A_j)\subseteq A_j$ for all $j$, and every
$g\in E$ with $g\in\langle a\rangle A_j$ for all $j$ lies in $\langle a\rangle$.
\item[(b)] For $s\in E$ the map $\pos s$ is injective, $\beta\circ\pos s=\mathrm{id}_B$,
$\eta\circ\pos s=1$, and $\pos s(B)$ has infinite index in $D$.
\item[(c)] For every $\delta\colon E\to\N\cup\{\infty\}$ there is a residual normal $p$-chain $R$ of $D$
such that for all $j\in\N$ and $s\in E$
\[
\pos s^{-1}(R_j)=N_{j+2}\cap K_{b_j(s)},\qquad R_j\le\beta^{-1}(N_2),\qquad \eta(R_j)\subseteq A_j,
\]
and every $d\in D$ with $d\in\pos s(B)R_j$ for all $j$ lies in $\pos s(B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Preimages and finite intersections of normal subgroups of $p$-power index have $p$-power index,
and $A$ decreases as $N$ does. If $g\in A_j$ for all $j$, then $u(g)\in\bigcap_mN_m=\{1\}$, so $g=1$ as $u$ is injective. As
$r^2=r$, $r(A_j)\subseteq A_j$. If $g=a^{n_j}x_j$ with $x_j\in A_j$, then
$gr(g)^{-1}=a^{n_j}x_jr(x_j)^{-1}a^{-n_j}\in A_j$ for all $j$, so $g=r(g)\in\langle a\rangle$.

(b) For a group $P$ let $B_P$ be the free product of copies of $(k,+)$ indexed by $P\times\{0,1\}$,
with $c\in P$ acting by $\tau_c$, which moves the letter at $(x,\epsilon)$ to $(cx,\epsilon)$. Let
$\kappa_{x,y}\colon B\to B_P$ send $U$ to the factor at $(x,0)$ and $V$ to that at $(y,1)$, and let
$\pi_{x,y}\colon B_P\to B$ send these two factors back and the others to $1$. Let
$\Phi\colon D\to B_E\rtimes E$ be $\kappa_{1,1}$ on $B$ and the inclusion on $E$. The map
$\Psi(n,e)=\chi(n)e$, where $\chi$ sends the letter $t'$ at $(x,\epsilon)$ to
$xu_{\epsilon+1}(t')x^{-1}$, is a homomorphism as $\chi\tau_c=c\chi(\cdot)c^{-1}$, and
$\Psi\Phi=\mathrm{id}$. As $\Phi(su_2(t')s^{-1})=\tau_s\kappa_{1,1}(u_2(t'))$, $\Phi\pos s=\kappa_{1,s}$,
which is injective. The identities for $\beta,\eta$ hold on generators, and the cosets
$t^n\pos s(B)$, $n\in\N$, are distinct as $\eta$ kills $\pos s(B)$.

We next build the pair kernels. Let $P$ be a finite group, $m\ge2$, $b'\colon P\to\N$, and let $\ell$ be an
injection of $P\times\{0,1\}$ into a finite field $L\supseteq k$. With $\alpha_0(t')=t'^h$,
$\alpha_1(t')=t'$ and
\begin{equation}\label{eq:rank-one}
\Theta(a,b)=\begin{pmatrix}1\\a\end{pmatrix}\begin{pmatrix}-b&1\end{pmatrix},\qquad
\Theta(a,b)\Theta(c,d)=(c-b)\Theta(a,d),
\end{equation}
sending the letter $t'$ at $f=(x,\epsilon)$ to $I+z\alpha_\epsilon(t')\Theta(\ell(f),\ell(f))$ defines
$\rho\colon B_P\to\mathrm{GL}_2(L[z])$, as $\Theta(a,a)^2=0$. Let $T_{c,S}$ be $\rho\circ\tau_c\circ\epsilon_S$
modulo $z^m$, where $\epsilon_S$ erases the letters at $S\subseteq P\times\{0,1\}$; put
$\Lambda=\bigcap_{c,S}\ker T_{c,S}$ and $J=\Lambda\cap\bigcap_{x,y}\pi_{x,y}^{-1}(K_{b'(x^{-1}y)})$.
We show, for $x,y\in P$:
\begin{enumerate}[label=(\roman*)]
\item $J$ is normal of $p$-power index in $B_P$, and $\tau_c(J)\subseteq J$ for $c\in P$;
\item a reduced word of length $l$ with $0<l<m$ does not lie in $\Lambda$;
\item a reduced word of length $l<m$ with a letter at some $f\notin\{(x,0),(y,1)\}$ does not lie in
$\kappa_{x,y}(B)\Lambda$;
\item $\kappa_{x,y}^{-1}(J)=N_m\cap K_{b'(x^{-1}y)}$.
\end{enumerate}
(i) Each $T_{c,S}(g)$ is $I+zA$, with $(I+zA)^{p^m}=I$, so $J$ is normal of $p$-power index, and
$\tau_c(J)\subseteq J$ since $T_{c,S}\tau_{c'}=T_{cc',c'^{-1}S}$ and
$\pi_{x,y}\tau_c=\pi_{c^{-1}x,c^{-1}y}$.

(ii) For a nonempty reduced word $w$ of length $l$, with letters $t_i$ at $f_i=(x_i,\epsilon_i)$ numbered
$1,\dots,l$, the matrix $\rho(w)=\prod_i\bigl(I+z\alpha_{\epsilon_i}(t_i)\Theta(\ell(f_i),\ell(f_i))\bigr)$ has
no coefficient above $z^l$, and by \eqref{eq:rank-one} its coefficient at $z^l$ is
\[
\prod_{i=1}^l\alpha_{\epsilon_i}(t_i)\prod_{i=1}^{l-1}\bigl(\ell(f_{i+1})-\ell(f_i)\bigr)\,\Theta(\ell(f_1),\ell(f_l))\ne0,
\]
as $t_i\ne0$, $f_{i+1}\ne f_i$ and $\ell$ is injective. If $l<m$, then $T_{1,\emptyset}(w)\ne I$.

(iii) Suppose $w=\kappa_{x,y}(g)\lambda$ with $g\in B$ and $\lambda\in\Lambda$. As $\epsilon_{\{f\}}$ fixes
$\kappa_{x,y}(B)$ and $\lambda\in\ker T_{1,\emptyset}\cap\ker T_{1,\{f\}}$, we get
$T_{1,\emptyset}(w)=T_{1,\emptyset}(\kappa_{x,y}(g))=T_{1,\{f\}}(w)$. Now $l\ge1$, and
$\rho(\epsilon_{\{f\}}(w))$ is a product of fewer than $l$ factors $I+zA$, the empty product being
$\rho(1)=I$, so its coefficient at $z^l$ is $0$, whereas that of $\rho(w)$ is not by (ii); as $l<m$,
this is a contradiction.

(iv) Let $\theta_0=\ell(x,0)\ne\theta_1=\ell(y,1)$ and $\iota\in k$ with $\iota^2=-1$ (as
$q\not\equiv3\pmod4$). The invertible frame
$F=\left(\begin{smallmatrix}\iota&1\\\iota\theta_0&\theta_1\end{smallmatrix}\right)$ satisfies
\[
\Theta(\theta_0,\theta_0)F=\iota(\theta_0-\theta_1)F\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right),\qquad
\Theta(\theta_1,\theta_1)F=\iota(\theta_0-\theta_1)F\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right),
\]
so $\rho\kappa_{x,y}(g)F$ is $F$ times $M(g)$ with $z$ replaced by $\iota(\theta_0-\theta_1)z$, and
$\ker T_{1,\emptyset}\kappa_{x,y}=N_m$. Any other test erases $(x,0)$ or $(y,1)$, and then kills $U$ or
$V$, so that its kernel on $B$ contains $H\supseteq N_m$, or equals $T_{1,\emptyset}\kappa_{cx,cy}$ on
$B$, with kernel $N_m$. Hence $\kappa_{x,y}^{-1}(\Lambda)=N_m$. Finally $\pi_{x',y'}\kappa_{x,y}$ is
$\mathrm{id}_B$ for $(x',y')=(x,y)$ and kills $H$ otherwise, which gives (iv).

(c) Let $f_j\colon E\to P_j=E/A_j$, a finite $p$-group. Then
$b_j(sx)=b_j(s)$ for $x\in A_j$, and $b_i(s)\le b_j(s)$ for $i\le j$ as $A$ decreases. Let $J_j$ be $J$ for $P_j$,
$m=j+2$ and $b'_j(f_js)=b_j(s)$; let $\Phi_j$ be $\Phi$ followed by $f_j$ on labels and on $E$, so
$\Phi_j\pos s=\kappa_{1,f_js}$; and let $U_j=\Phi_j^{-1}(J_j\rtimes\{1\})$, normal of $p$-power index by
(i), with $\pos s^{-1}(U_j)=N_{j+2}\cap K_{b_j(s)}$ by (iv). Then
$R_j=\beta^{-1}(N_2)\cap\bigcap_{i\le j}U_i$ decreases, is normal of $p$-power index, satisfies
$\pos s^{-1}(R_j)=N_{j+2}\cap K_{b_j(s)}$ as $N$, $K$ and $i\mapsto b_i(s)$ are monotone, and
$\eta(R_j)\subseteq A_j$, as the $P_j$-component of $\Phi_j(d)$ is $f_j(\eta(d))$.

Let $d\in D$ with $d\in\pos s(B)R_j$ for all $j$. Then $\eta(d)\in\bigcap_jA_j=\{1\}$, so
$\Phi(d)=(n,1)$ with $n\in B_E$. Let $w$ be the reduced word of $n$ and $l$ its length. Choose $j\ge l$
such that $f_j$ is injective on the union of the first coordinates of all letters of $w$ and $\{1,s\}$.
This is possible by residuality and nesting. Relabelling by $f_j$ sends $w$ to a reduced word $\bar w$
of length $l$, as adjacent letters keep distinct labels, and $\bar w$ represents the
$B_{P_j}$-component of $\Phi_j(d)$. Writing $d=\pos s(g_0)y$ with $g_0\in B$ and $y\in R_j\subseteq U_j$,
this component is $\kappa_{1,f_js}(g_0)\lambda$ with $\lambda\in J_j\subseteq\Lambda$, and $l<j+2$.
\begin{itemize}
\item Residuality. If $d\in R_j$ for all $j$, the same holds with $g_0=1$, so $\bar w\in\Lambda$; by (ii)
$\bar w$ is empty, hence $n=1$, and $d=1$ as $\Phi$ is injective.
\item Erasure. If $d\notin\pos s(B)$, then $n\notin\kappa_{1,s}(B)$, as $\Phi\pos s=\kappa_{1,s}$ and $\Phi$
is injective. A word whose letters all lie at $(1,0)$ and $(s,1)$ lies in $\kappa_{1,s}(B)$, so $w$ has
a letter at some $(x,\epsilon)\notin\{(1,0),(s,1)\}$, and by the choice of $j$ the corresponding letter
of $\bar w$ lies at $(f_jx,\epsilon)\notin\{(1,0),(f_js,1)\}$. This contradicts (iii) for $P_j$, $m=j+2$
and the pair $(1,f_js)$. So $d\in\pos s(B)$.
\end{itemize}
\end{proof}

For a sequence $c$ of subgroups of a group $E'$ and $\delta\colon E'\to\N\cup\{\infty\}$,
define $b_j(s)$ with $c_j$ in place of $A_j$, and call $\delta$ a depth function for $c$ if for all
$i\in\N$ and $s$ with $i\le\delta(s)$ there is $j$ with $i\le\delta(sx)$ for all $x\in c_j$.

\begin{lemma}[Depth convergence]\label{lem:depth-convergence}
Always $b_j(s)\le\delta(s)$. Let $c$ be decreasing. If $\delta$ is a depth function for $c$, then $b_j(s)=\delta(s)$ for all
large $j$ when $\delta(s)\in\N$, and $b_j(s)\to\infty$ when $\delta(s)=\infty$. If
$\bigcap_jc_j=\{1\}$ and $\{s:\delta(s)<i\}$ is finite for every $i\in\N$, then $\delta$ is a depth
function for $c$.
\end{lemma}

\begin{proof}
Test $x=1$. For $i\le\delta(s)$ and $j_0$ as in the definition, nesting gives $b_j(s)\ge i$ for
$j\ge\max(j_0,i)$. For the last claim take $j$ with $s^{-1}s'\notin c_j$ for the finitely many $s'$
with $\delta(s')<i$, all different from $s$.
\end{proof}

\section{The two groups and their periodic models}\label{sec:hosts}


With $D=B*E$, $\beta$ and $\pos s$ as in \cref{prop:depth-chain}, let $\theta_\gamma\colon D\to D$, $\gamma\in E$,
equal $\pos\gamma$ on $B$ and the identity on $E$; it fixes $U$ and conjugates $V$ by $\gamma$.

\begin{proof}[Proof of \cref{thm:extension}]
In $F\wr\Z=F^{\Z}\rtimes\Z$ let $\varsigma$ generate $\Z$, put $\dot s=(n\mapsto s^n,0)$ and
$d(f)=(n\mapsto f,0)$, and let $P=\langle\varsigma,\dot s:s\in S\rangle$. With $\mathrm E_3(R)$ the
subgroup of $\mathrm{GL}_3(R)$ generated by elementary matrices and $[g]$ the basis element of $g\in P$,
\begin{equation}\label{eq:kazhdan-host}
G=\ker\bigl(\mathrm E_3(\F_p[P])\to\mathrm E_3(\F_p)\bigr),\qquad
\iota(f)=\mathrm{diag}\bigl([d(f)],1,1\bigr),
\end{equation}
the map applying the augmentation entrywise. As $\dot s\varsigma\dot s^{-1}\varsigma^{-1}
=d(s)$ and $S$ generates $F$, the injective homomorphism $d$ maps $F$ into $[P,P]$. For units $u,v$,
the diagonal matrices $\mathrm{diag}(u,u^{-1},1)$ and $\mathrm{diag}(v,1,v^{-1})$ are elementary, and
their commutator is $\mathrm{diag}([u,v],1,1)$. This proves $\mathrm{diag}(u,1,1)\in\mathrm E_3$ for
$u$ in the commutator subgroup of the units, so $\iota\colon F\to G$ is an injective homomorphism,
$[d(f)]$ having augmentation $1$. $G$ has finite index in $\mathrm E_3(\F_p[P])$, which is finitely
generated and has property (T) for real Hilbert spaces since $\F_p[P]$ is a finitely generated ring
of characteristic $p$; this passes to $G$, which is thus finitely generated, and implies
\cref{def:property-t} (B0080 and the GroupApproximation library of SauersML, both shipped in
\cite{clarelab2026math}). Property (T) of the group generated by elementary $n\times n$ matrices over
any finitely generated associative ring, $n\ge3$, is \cite[Theorem~1.1]{EJZ}.

Let $\tau\in\Aut F$, $\tau(s)=k_ssk_s^{-1}$ for $s\in S$. Applying $\tau$ to the coordinates gives $\hat\tau\in
\Aut(F\wr\Z)$ fixing $\varsigma$, with $\hat\tau d=d\tau$ and $\hat\tau(\dot s)=d(k_s)\dot{s}\,
d(k_s)^{-1}\in P$, so $\hat\tau(P)\le P$. As $\tau^{-1}(s)=k'sk'^{-1}$ with $k'=\tau^{-1}(k_s^{-1})$,
also $\hat\tau^{-1}(P)\le P$, giving $\tau_P\in\Aut P$ with $\tau_Pd=d\tau$. Permuting the basis of
$\F_p[P]$ by $\tau_P$ preserves the augmentation, and acting entrywise with it and its inverse yields
$\sigma\in\Aut G$; on~\eqref{eq:kazhdan-host} it gives $\sigma\iota=\iota\tau$.

Let $c$ be a residual normal $p$-chain of $F$. Modulo $c_j$ each generating power sequence has period
dividing $\idx F{c_j}$. Consequently reduction of coordinates and reduction of the shift modulo
$p^j\idx F{c_j}$ define a homomorphism on $P$ to a finite wreath product of $p$-groups. Its kernel,
the set of elements of $P$ with $\Z$-part in
$p^j\idx F{c_j}\Z$ and coordinates in $c_j$, forms as $j$ varies a residual normal $p$-chain $L$ of $P$ with
$d^{-1}L_j=c_j$ and $\bigcap_j(d(F)\vee L_j)=d(F)$, and the kernels $c'_j$ of reduction
$G\to\mathrm{GL}_3(\F_p[P/L_j])$ form a residual normal $p$-chain with $\iota^{-1}c'_j=d^{-1}L_j=c_j$
and $\bigcap_j(\iota(F)\vee c'_j)=\iota(F)$; the index is a power of $p$ since
invertible matrices over $\F_p[Q]$, $Q$ a finite $p$-group, with augmentation the identity have
$p$-power order. These chain facts are proved in B0080 \cite{clarelab2026math}.
\end{proof}

For the free host fix a right transversal $T_0\subseteq B$ of $H$ with $1\in T_0$, so that each $g\in B$ is $h_gt_g$ with unique $h_g\in H$, $t_g\in T_0$; then $h_{hg}=hh_g$ and $t_{hg}=t_g$ for $h\in H$.
Fix an isomorphism of $H$ with the free group on $\Fin((q-1)^2)$, let $\Sigma=\Fin((q-1)^2)\sqcup
(T_0\times\{a,t\})$, and let $\Phi_0\colon F(\Sigma)\to D$ send $l\in\Fin((q-1)^2)$ to the $l$-th basis
element of $H\le B$ and $(v,z)$ to $vzv^{-1}$.

\begin{lemma}\label{lem:free-host}
Let $r=\#\Sigma$ and let $\Phi\colon F_r\to D$ be $\Phi_0$ composed with the isomorphism induced by a
fixed bijection $\Fin r\to\Sigma$. Then $\Phi$ is injective and $\Phi(F_r)=\{x\in D:\beta(x)\in H\}$. Hence
$\pos s(h)\in\Phi(F_r)$ for $s\in E$, $h\in H$, and $E\le\Phi(F_r)$.
\end{lemma}

\begin{proof}
Let $\lambda\colon D\to F(B\times\{a,t\})\rtimes B$, $B$ translating first coordinates on the left, send $g\in B$ to $(1,g)$ and $z$ to $((1,z),1)$,
and let $\chi\colon H\to F(\Sigma)$ be the fixed isomorphism onto the free factor on $\Fin((q-1)^2)$.
Extend $(g,z)\mapsto\chi(h_g)(t_g,z)\chi(h_g)^{-1}$ uniquely to a homomorphism
$\rho\colon F(B\times\{a,t\})\to F(\Sigma)$; as $h_{hg}=hh_g$ and $t_{hg}=t_g$, $\rho$ turns translation by
$h\in H$ into conjugation by $\chi(h)$. Inductively, $\lambda\Phi_0(x)=(y,h)$ gives $h\in H$ and
$x=\rho(y)\chi(h)$, so $\Phi_0$ is injective. Conjugating $vzv^{-1}$ by $b\in B$ gives
$h_{bv}(t_{bv}zt_{bv}^{-1})h_{bv}^{-1}$, which belongs to the image. Since $H\trianglelefteq B$, the image is
normalised by $B$. It contains $E$, hence the normal closure of $E$, namely $\ker\beta$, and it contains
$H$, so it contains $\beta^{-1}(H)$. Conversely $\beta\Phi_0\in H$ on generators, and $\beta\pos s=\mathrm{id}_B$
and $\beta(E)=1$ give the last assertions.
\end{proof}

\begin{lemma}\label{lem:twist}
For $\gamma,\gamma',s\in E$, $\theta_\gamma\pos s=\pos{s\gamma}$, $\theta_\gamma\theta_{\gamma'}=\theta_{\gamma'\gamma}$ and $\beta\theta_\gamma=
\beta$; $\theta=\theta_t$ is an automorphism of $D$ and $\theta^m\pos s=\pos{st^m}$ for $m\in\N$. There
is $\theta'\in\Aut F_r$ with $\Phi\theta'=\theta\Phi$. Let $\Gamma$ and $\kappa\colon D\to\Gamma$ be $G$ and
$\iota$ of~\eqref{eq:kazhdan-host} for $F=D$, $S=U\cup V\cup\{a,t\}$. Then $\kappa$ is injective, there is $\sigma\in\Aut\Gamma$ with
$\sigma\kappa=\kappa\theta$, and every residual normal $p$-chain $R$ of $D$ has a residual normal
$p$-chain $c$ of $\Gamma$ with $\kappa^{-1}c_j=R_j$ and $\bigcap_j(\kappa(D)\vee c_j)=\kappa(D)$.
\end{lemma}

\begin{proof}
The identities hold on $U$, $V$ and $E$, and $\theta_1=\mathrm{id}$, so $\theta^{-1}=\theta_{t^{-1}}$;
induction gives the powers. Since $\beta\theta^{\pm1}=\beta$, both preserve $\Phi(F_r)$
(\cref{lem:free-host}). $U\cup V\cup\{a,t\}$ generates $D$, and $\theta^{\pm1}$ sends $u\in U$, $v\in V$, $a$, $t$ to
$u$, $t^{\pm1}vt^{\mp1}$, $a$, $t$; the proof of \cref{thm:extension} gives $\sigma$ and $c$.
\end{proof}

For $N\le B$ let $C(N)$ be as in \cref{sec:chains}, and $\nu(N)$ for $N\trianglelefteq B$ of
finite index; put $D_{m,i}=N_{m+2}\cap K_i$, $W_0=U\cup V$, and for $i\in\N$ let
\begin{equation}\label{eq:common-models}
Y_i=\bigl\{x\colon B\to k:\ \text{for every finite }W\subseteq B\text{ some }x'\in
C(D_{m,i}),\ m\in\N,\text{ has }\restr{x'}W=\restr xW\bigr\}.
\end{equation}
In case (a), $\vartheta\colon B\to\Gamma$ is an injective homomorphism to a group,
$L=\vartheta(B)$, $\alpha\colon A\to k$ is an additive bijection, $f=q^2$, and $Y^L=\{y\colon L\to A:
\alpha\circ y\circ\vartheta\in Y\}$ for $Y\subseteq k^B$. In case (b), $\vartheta\colon H\to\Gamma$
is one, $L=\vartheta(H)$, $\alpha\colon A\to k^{T_0}$ is an additive bijection, $f=1$, and
$Y^L=\{y:(g\mapsto\alpha(y(\vartheta(h_g)))(t_g))\in Y\}$. Let $Z=Y^L$ for $Y$ the grid functions,
and for $M\le\Gamma$ let $\Fix_MZ$ be the set of $y\in Z$ with $y(ml)=y(l)$ for $m\in L\cap M$, $l\in L$.

\begin{lemma}\label{lem:matching-rates}
In either case let $i\in\N$, $b\colon\N\to\N$ and $c_j\le\Gamma$ with $\vartheta^{-1}(c_j)
=D_{j,b_j}$ for all $j$. Put $I_j=\idx L{L\cap c_j}$, $C_j=C(D_{j,i})^L$ if $i\le b_j$ and
$C_j=\{0\}$ otherwise.
\begin{enumerate}[label=(\roman*)]
\item $y\in Z$ if and only if for every $l\in L$ the map $w\mapsto\alpha(y(l\vartheta(w)))$ on $W_0$, respectively, in case (b), for every $l\in L$ and $v\in T_0$ the map $w\mapsto\alpha(y(l\vartheta(h_{vw})))(t_{vw})$ on $W_0$, satisfies the grid conditions at $1$. $Y_i^L\subseteq Z$ is closed, for discrete $A$, and invariant under
$y\mapsto y(l_0\,\cdot)$, $l_0\in L$.
\item Each $C_j$ is invariant under these maps and $y(ml)=y(l)$ for $y\in C_j$, $m\in L\cap c_j$,
$l\in L$. If $i\le b_j$ for large $j$, then for every finite $W\subseteq L$ the restrictions to $W$ of
$C_j$ and of $Y_i^L$ coincide for large $j$.
\item $\log\#\Fix_{c_j}Z/I_j=(\log q)\nu(D_{j,b_j})/f$. If $b_j=i$ for large $j$ and
$\nu(D_{m,i})\to x$ as $m\to\infty$, then $\log\#\Fix_{c_j}Z/I_j$ and $\log\#C_j/I_j$ tend to $(\log q)x/f$; if
$b_j\to\infty$, both tend to $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $C(D_{m,i})$ increases with $m$, witnesses on $W$ may be taken at a common $m$: so $Y_i$ is an
additive subgroup, and as $W$ meets finitely many restrictions and $C(D_{m,i})\subseteq Y_i$, the
restrictions to $W$ of $Y_i$ and of $C(D_{m,i})$ agree for large $m$. Each $C(N)$ for $N\trianglelefteq B$ is invariant under
$x\mapsto x(g_0\,\cdot)$ by normality, hence so is $Y_i$; testing on the lines $gW_0$ gives the grid
conditions, and a failed test on $W$ is an open condition.

In case (a), $y\mapsto\alpha\circ y\circ\vartheta$ is an additive bijection onto $k^B$ intertwining
translations; in case (b) so is $x\mapsto z$, $z(h)(v)=x(hv)$, onto $(k^{T_0})^H$ for translations by $H$,
preserving $M$-periodicity, $M\le H$, and the grid conditions at $hv$ read
\begin{equation}\label{eq:recoding}
w\longmapsto x(hvw)=z(hh_{vw})(t_{vw}),\qquad w\in W_0,
\end{equation}
with $\restr z{W'}$ given by $\restr x{W'T_0}$. So (i) holds, and all properties pass to the transports.

If $i\le b_j$ then $D_{j,b_j}\le D_{j,i}$, so $C_j$ consists of $c_j$-periodic maps, and (ii) follows.
By the transport $\#\Fix_{c_j}Z=\#C(D_{j,b_j})$, while $I_j=\idx B{D_{j,b_j}}=q^2\idx H{D_{j,b_j}}$ in
case (a) and $I_j=\idx H{D_{j,b_j}}$ in case (b); \cref{lem:periodic-counts} gives the formula in
(iii). If $b_j=i$ eventually, then eventually $\#C_j=\#\Fix_{c_j}Z$ and both rates equal
$(\log q)\nu(D_{j,i})/f$. If $b_j\to\infty$, then $\nu(D_{j,b_j})\to0$ by \cref{lem:periodic-counts},
and $1\le\#C_j\le\#C(D_{j,b_j})$ for large $j$ squeezes the lower rate.
\end{proof}

Let $M_D=\eta^{-1}\langle a\rangle\le D$. Chains of a group and of a subgroup or image are compared as
follows.

\begin{lemma}\label{lem:transfer}
\begin{enumerate}
\item[(a)] Let $\Gamma$ and $\Delta$ be groups, $\iota\colon\Delta\to\Gamma$ a homomorphism and $c$ a sequence of normal subgroups of $\Gamma$ separating $\iota(\Delta)$. If $\iota^{-1}c$ separates $H'\le\Delta$, then $c$ separates $\iota(H')$; if $\iota$ is injective and $\idx\Delta{H'}$ is infinite, so is $\idx\Gamma{\iota(H')}$.
\item[(b)] Let $\Gamma$ and $\Delta$ be groups, $\iota\colon\Gamma\to\Delta$ a homomorphism, $c$ a sequence of subgroups of $\Delta$, $H'\le\Gamma$ and $K\le\Delta$ with $\iota(H')\subseteq K$ and $\iota^{-1}(K)\subseteq H'$. If $c$ separates $K$, then $\iota^{-1}c$ separates $H'$. If $\iota$ is injective and $c$ a residual chain, $\iota^{-1}c$ is a residual chain. If $N\trianglelefteq\Delta$ has index a power of $p$, so has $\iota^{-1}(N)$. If $\Delta=D$ and $E\subseteq\iota(\Gamma)$, then $\idx\Gamma{\iota^{-1}(M_D)}$ is infinite.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $g=\iota(d)$ with $d\notin H'$ and $g=\iota(h)r$ with $h\in H'$, $r\in c_j$, then
$h^{-1}d\in\iota^{-1}(c_j)$ and $d\in H'\vee\iota^{-1}(c_j)$, which fails for large $j$. If
$g\notin\iota(\Delta)$, then eventually $g\notin\iota(\Delta)\vee c_j\supseteq\iota(H')\vee c_j$. For
injective $\iota$, distinct cosets of $H'$ have distinct images.

(b) If $g\notin H'$, then $\iota(g)\notin K$, and $g\in H'\vee\iota^{-1}(c_j)$ would give
$\iota(g)\in K\vee c_j$. Preimages under an injective map keep the chain axioms, and
$\idx\Gamma{\iota^{-1}(N)}=\idx{\iota(\Gamma)}{\iota(\Gamma)\cap N}$ divides $\idx\Delta N$. Finally the
elements of $\Gamma$ mapping to $t^k$, $k\in\N$, lie in distinct cosets of $\iota^{-1}(M_D)$, since
$\eta(t^{l-k})\in\langle a\rangle$ forces $l=k$.
\end{proof}

\section{A fixed Haar law and all its block projections}\label{sec:haar}


This section proves \cref{thm:haar,thm:range,thm:sums} with products of countably many blocks, block
$k$ carrying the transported space $Y_{\ell(k)}$ of \eqref{eq:common-models} at the position $a^k$.
In the measure test the frequencies of all tested blocks are compared jointly with the one fixed law;
the product formula therefore tests a longer prefix jointly and projects afterwards, in the order of
the extrema of \cref{def:coord-entropies}.

Let $A$ be a finite abelian group with the discrete $\sigma$-algebra and $d>0$. For $x\colon\N\to A$
let $x_{[k]}\colon\Fin d\to A$, $x_{[k]}(t)=x(kd+t)$, be its $k$-th block. For $L_k\le G$ and additive
subgroups $Y_k$ of $(A^{\Fin d})^{L_k}$ put
\[
\Pi(d,L,Y)=\bigl\{x\in(A^{\N})^G:\ (l\mapsto x(gl)_{[k]})\in Y_k\text{ for all }k\in\N,\ g\in G\bigr\}.
\]
For $L\le G$, a finite $W_0\subseteq L$ and an additive subgroup $P$ of $(A^{\Fin d})^{W_0}$ let
$Z(L,W_0,P)$ be the set of $y\colon L\to A^{\Fin d}$ with $(w\mapsto y(lw))\in P$ for all $l\in L$, and
for $N\le G$ let $\Fix_NZ$ consist of the $y\in Z$ with $y(ml)=y(l)$ for $m\in L\cap N$, $l\in L$.

\begin{proposition}[Product formula]\label{prop:product-formula}
Let $A$ and $d>0$ be as above, $G$ a group and, for $k\in\N$, let $L_k\le G$, let $Y_k$ be an
additive subgroup of $(A^{\Fin d})^{L_k}$, let $W_k\subseteq L_k$ be finite, $P_k$ an additive
subgroup of $(A^{\Fin d})^{W_k}$ and $Z_k=Z(L_k,W_k,P_k)$. Let $c=(c_j)_{j\in\N}$ be normal subgroups
of finite index of $G$, $I_{jk}=\idx{L_k}{L_k\cap c_j}$, $\gamma_k\in\R$ and $X=\Pi(d,L,Y)$.
\begin{enumerate}
\item[(a)] If $Y_k\subseteq Z_k$ and $\log\card{\Fix_{c_j}Z_k}/I_{jk}\to\gamma_k$ for every $k$, then
$\htop{\first{Kd}(X)}c\le\sum_{k<K}\gamma_k$ for every $K\in\N$.
\item[(b)] Suppose that every $L_k$ has infinite index; $(l\mapsto y(l_0l))\in Y_k$ for $y\in Y_k$,
$l_0\in L_k$; every $g\notin L_k$ satisfies $g\notin L_k\vee c_j$ for all large $j$; the $C_{jk}$
are additive subgroups of $(A^{\Fin d})^{L_k}$ stable under these translations, with $y(ml)=y(l)$
for $y\in C_{jk}$ and $m\in L_k\cap c_j$, whose restrictions to each finite $F\subseteq L_k$ equal
those of $Y_k$ for all large $j$; $\mu$ is a probability measure on $(A^{\N})^G$ with $\mu(X)=1$
and $(x\mapsto x+y)_*\mu=\mu$ for $y\in X$; and $\log\card{C_{jk}}/I_{jk}\to\gamma_k$ as
$j\to\infty$ for every $k$. Then $\sum_{k<K}\gamma_k\le\hmeas{(\first{Kd})_*\mu}c$ for every
$K\in\N$.
\item[(c)] Under the hypotheses of (a) and (b), if moreover $\gamma_k\ge0$ for every $k$, then
$\hcmeas\mu c=\hctop Xc=\sum_{k\in\N}\gamma_k\in[0,+\infty]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The block maps $z\mapsto z_{[k]}$, $k<K$, on $A^{\Fin{Kd}}$ are additive and jointly injective,
and send $\first{Kd}(X)$ into the coinduced shifts of the $Z_k$. By \cref{lem:residual-counts},
$\htop{\first{Kd}(X)}c$ is at most the sum over $k<K$ of the limits of $\log$ of the number of
$\phi\colon G/c_j\to A^{\Fin d}$ with all $W_k$-names in $P_k$, divided by $\idx G{c_j}$. By
\cref{lem:orbit-names}(a),(b) this number is $\card{\Fix_{c_j}Z_k}^{o_{jk}}$ with
$o_{jk}I_{jk}=\idx G{c_j}$, so the $k$-th limit is $\gamma_k$.

(b) Fix $K'\ge Kd$, a finite $W\subseteq G$ and $\delta>0$. Let $E_j$ be the finite additive group of
the $\phi\colon G/c_j\to A^{\N}$ with $(l\mapsto\phi(l^{-1}v)_{[k]})\in C_{jk}$ for all $k,v$ and
$\phi(v)_{[k]}=0$ for $k\ge j$; for $k<j$ the blocks $k$ of an element of $E_j$ are independent exact
models of the coinduced shifts of the $C_{jk}$. As $d\ge1$, the first $K'$ coordinates lie in the
blocks $k<K'$. Form $r$ and $\ell$ of \cref{lem:orbit-names} for each $L_k$. Let $j\ge K'$ be so
large that for every $k<K'$ the restrictions of $C_{jk}$ and $Y_k$ to the finite set
$\{\ell(w):w\in W\}\subseteq L_k$ agree and $r(w)^{-1}r(w')\notin L_k\vee c_j$ for $w,w'\in W$ with
$wL_k\ne w'L_k$ (\cref{lem:orbit-names}(c)). Let $D_j$ be the union over $k<K'$ of the sets of pairs
of \cref{lem:orbit-names}(f) for $L_k$, $c_j$ and $W$. By \cref{lem:orbit-names}(e) for each block
$k<K'$, with one point $v$, respectively with the two points $v,v'$ for $(v,v')\notin D_j$, and by
\cref{lem:orbit-names}(d), which replaces $\mathrm{Pat}_W(C_{jk})$ by $\mathrm{Pat}_W(Y_k)$ and
identifies the product over $k<K'$ of the latter with the $W$-names of $X$ on these blocks, the image
of $E_j$ under the $W$-name at $v$ on the first $K'$ coordinates is the image $R$ of $X$ under the
restriction to $W$ and the first $K'$ coordinates, and the image under the pair of $W$-names at $v$
and $v'$ is $R\times R$ for $(v,v')\notin D_j$. Moreover
$\card{D_j}\le\sum_{k<K'}\idx G{c_j}\card W^2I_{jk}$, so
$\card{D_j}/\idx G{c_j}^2\le\sum_{k<K'}\card W^2/o_{jk}\to0$ by \cref{lem:orbit-names}(b),(c),
which also give $\idx G{c_j}\ge o_{j0}\to\infty$. By (H3) after \cref{lem:standard-facts}, applied to
the restriction to $W$ and the first $K'$ coordinates, $(\first{K'})_*\mu$ gives each cylinder of a
pattern in $R$ the mass $1/\card R$, and each other cylinder, being disjoint from $X$, which has full mass, the mass $0$. With $P$ the number of maps
$W\to A^{\Fin{K'}}$, \cref{lem:second-moment}(c) for the additive maps $E_j\to(A^{\Fin{K'}})^W$ given
by the $W$-names at the points of $V=G/c_j$ shows that, once
$\card{D_j}<\delta^2\idx G{c_j}^2/(2P^3)$, fewer than half of the elements of $E_j$ have discrepancy
greater than $\delta$ from $(\first{K'})_*\mu$, so at least half of $E_j$ restricts into
$\Mmic{(\first{K'})_*\mu}{c_j}W\delta$. The restriction of $E_j$ to $Kd$ coordinates contains all
independent choices of the first $K$ exact models when $j\ge K$, by extending them with zero blocks;
these number $\prod_{k<K}\card{C_{jk}}^{o_{jk}}$ (\cref{lem:orbit-names}(a)). Restriction is additive
on $E_j$, so its fibres have equal size, and the restrictions of the successful elements contain at
least half the cardinality of this full image (the observation after \cref{lem:second-moment}). Hence
\[
\frac{\log\card{\rest{Kd}{K'}\bigl(\Mmic{(\first{K'})_*\mu}{c_j}W\delta\bigr)}}{\idx G{c_j}}
\ge\sum_{k<K}\frac{\log\card{C_{jk}}}{I_{jk}}-\frac{\log2}{\idx G{c_j}}
\]
for large $j$, and the right side tends to $\sum_{k<K}\gamma_k$, for every $K'$, $W$, $\delta$; at
$K'=Kd$ this is (b).

(c) The bound in the proof of (b), for all $K'\ge Kd$, is a lower bound for the term $Kd$ of the
supremum defining $\hcmeas\mu c$; as $\gamma_k\ge0$, the series is a lower bound. For the
term $K$ of the supremum the test $K'=Kd$ is admissible and projection does not increase a count, so
$\hctop Xc\le\sup_K\htop{\first{Kd}(X)}c\le\sum_k\gamma_k$ by (a). The estimates meet by
\cref{lem:standard-facts}.
\end{proof}

The weights come from the setting of \cref{lem:periodic-counts}: put
$\ell(k)=\max\{i\le k:\idx B{K_i}\le k+2\}$, which exists since $K_0=B$.

\begin{lemma}[Weights]\label{lem:weights}
Let $w_k=(\log q)\lambda_{\ell(k)}/q^2$ and $w'_k=(\log q)\lambda_{\ell(k)}$. Then
$(\log q)/(q^2(k+2))\le w_k\le(\log q)/\idx B{K_{\ell(k)}}$, $w_k>0$, $w'_k=q^2w_k$, both sequences
tend to $0$ and are not summable, and for every
$x\in[0,+\infty]$ there are $T,T'\subseteq\N$ with $\sum_{k\in T}w_k=x=\sum_{k\in T'}w'_k$.
\end{lemma}

\begin{proof}
The bounds follow from $1/\idx B{K_i}\le\lambda_i\le q^2/\idx B{K_i}$ (\cref{lem:periodic-counts}) and
$\idx B{K_{\ell(k)}}\le k+2$, and give positivity and divergence. Every $i$ is admissible in $\ell(k)$
for $k\ge\max(i,\idx B{K_i})$, so $\ell(k)\to\infty$, and $w_k\to0$ as
$\lambda_{\ell(k)}\le\nu(N_2\cap K_{\ell(k)})\to0$ by \cref{lem:periodic-counts}(b),(c). For finite $x$ take $k$ into $T$
when the sum $s_k$ of earlier chosen terms has $s_k+w_k\le x$; if $\sup_ks_k<x$, all late $k$ are
taken and the divergent tail is at most $\sup_ks_k$. Take $T=\N$ for $x=+\infty$, and $x/q^2$ for $w'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:haar,thm:range,thm:sums}]
Fix a prime $p$, the setting of \cref{lem:periodic-counts} with $h=p^3$, $q=p^6$, and $D=B*E$ with
the positions $\pos s$ of \cref{prop:depth-chain}. In the first host, $\kappa\colon D\to\Gamma$ is
injective, $\Gamma$ is countable, and every residual normal $p$-chain $R$ of $D$ has a residual normal
$p$-chain $c$ of $\Gamma$ with $\kappa^{-1}c_j=R_j$ and $\bigcap_j(\kappa(D)\vee c_j)=\kappa(D)$; the
group $\Gamma=G$ and the map $\kappa=\iota$ of \eqref{eq:kazhdan-host} for $F=D$ qualify
(\cref{lem:twist}), $G$ being finitely generated with property (T) by \cref{thm:extension}. In the
second, $\Gamma=F_r$ and $\Phi\colon F_r\to D$ is the injection of \cref{lem:free-host}, whose image
contains $E$ and every $\pos s(H)$, and $\beta\Phi(g)\in H$ for all $g$. Let $L_k$ be
$\kappa\pos{a^k}(B)$, respectively $\Phi^{-1}\pos{a^k}(H)$, let $d=6$, respectively $d=6\,\#T_0$, so
that $\F_p^{\Fin d}$ is additively the field of $q$ elements, respectively its power by $T_0$, let
block $k$ carry $Y_{\ell(k)}^{L_k}$ of \cref{lem:matching-rates} with $\vartheta=\kappa\pos{a^k}$,
respectively $\Phi^{-1}\pos{a^k}$, and let $X$ be their product. It is closed and shift-invariant.
Fix $\mu$ with $\mu(X)=1$, invariant under translation by $X$, by (H1) after \cref{lem:standard-facts}.

The chain depends on $T\subseteq\N$ through $\delta_T\colon E\to\N\cup\{\infty\}$,
\begin{equation}\label{eq:ell}
\delta_T(a^k)=\ell(k)\quad(k\in T),\qquad\delta_T(s)=\infty\quad\text{otherwise},
\end{equation}
well defined as the powers of $a$ are distinct. Each $\{\delta_T<i\}$ is finite since $\ell(k)\to\infty$,
so by \cref{lem:depth-convergence} $b_j(a^k)=\ell(k)$ for large $j$ if $k\in T$, and $b_j(a^k)\to\infty$
if $k\notin T$. Let $R$ be a chain given by \cref{prop:depth-chain}(c) for $\delta_T$, so
$\pos s^{-1}R_j=N_{j+2}\cap K_{b_j(s)}$. In the first host let $c$ extend $R$. Let $g\notin L_k$. If
$g\notin\kappa(D)$, then $g\notin\kappa(D)\vee c_j$ for some $j$ and, by nesting, all later $j$. If
$g=\kappa(x)=\kappa\pos{a^k}(b)\,y$ with $y\in c_j$, then $x\in\pos{a^k}(B)R_j$; this fails for all large $j$, since by nesting it would otherwise hold for all $j$, and then \cref{prop:depth-chain}(c) would give $x\in\pos{a^k}(B)$. In the second host let $c_j=\Phi^{-1}R_j$: normal,
nested, of index dividing $\idx D{R_j}$, with trivial intersection by injectivity. If
$\Phi(g)=\pos{a^k}(b)$ then $b=\beta\Phi(g)\in H$ and $g\in L_k$; so for $g\notin L_k$, $\Phi(g)\notin\pos{a^k}(B)$, and by nesting and \cref{prop:depth-chain}(c) $\Phi(g)$ eventually leaves $\pos{a^k}(B)\vee R_j=\pos{a^k}(B)R_j\supseteq\Phi(L_k\vee c_j)$. Each $L_k$ has
infinite index, since the elements corresponding to the powers of $t$ have distinct $E$-components and
$\pos s(B)$ has trivial ones. \Cref{lem:matching-rates} at $i=\ell(k)$ gives the groups $C_{jk}$ and
both limits, equal to $v_k\ind T(k)$ with $v=w$ in the first host and $v=w'$ in the second. By
\cref{prop:product-formula}(c), and by \cref{prop:product-formula}(a),(b) with
\cref{lem:standard-facts} for $\first{md}(X)$, which has full mass for $(\first{md})_*\mu$,
\begin{equation}\label{eq:one-choice}
\hcmeas\mu c=\hctop Xc=\sum_{k\in T}v_k,\qquad
\hmeas{(\first{md})_*\mu}c=\htop{\first{md}(X)}c=\sum_{k<m,\,k\in T}v_k\quad(m\in\N).
\end{equation}

Freeness comes next: for $g\ne1$, $n\ge d$ and the additive group $\mathcal F_n(g)$ of the
$x\in(\F_p^{\N})^\Gamma$ with $x(g^{-1}h)(i)=x(h)(i)$ for all $h\in\Gamma$, $i<n$,
\begin{equation}\label{eq:freeness}
\mu(\mathcal F_n(g))=0 .
\end{equation}
$Y_{\ell(0)}=Y_0$ is infinite: it contains each $C(N_{m+2})$ ($K_0=B$), of $\log$-size at least
$(\log q)\idx B{N_{m+2}}/q^2$ (\cref{lem:periodic-counts}), and since $B$ is infinite and the
$N_{m+2}$ form a residual chain, their indices tend to infinity. Some $\zeta\in\Gamma$ has $\zeta^{-1}g\zeta\notin L_0$:
$\zeta=1$ if $g\notin L_0$, else $\zeta=\kappa(a)^{-1}$, respectively $\Phi^{-1}(a)^{-1}$, as conjugation by
$a$ moves $\pos1(B)$ to factors with label $a\ne1$, killed by the retraction onto the factors of
$\pos1(B)$, which fixes $\pos1(B)$. Write $\widetilde y$ for the transport of $y\in Y_{\ell(0)}$ to
$L_0$, the element of $Y_{\ell(0)}^{L_0}$ it gives, including the transversal recoding in the free
case. Placing $\widetilde y$ on $\zeta L_0$ in the first block and $0$ elsewhere maps $Y_{\ell(0)}$
additively and injectively into $X$; $g$ moves the values onto the disjoint coset $g\zeta L_0$, so distinct
$y$ give elements of $X$ distinct modulo $\mathcal F_n(g)$. Hence $\idx X{\mathcal F_n(g)\cap X}$ is infinite, and (H4)
after \cref{lem:standard-facts} applies. The points fixed by $\shift g$ lie in $\mathcal F_d(g)$, and $\mathcal F_n(g)$
is the $\first n$-preimage of those of $(\F_p^{\Fin n})^\Gamma$.

For \cref{thm:haar} take $(X,\mu)$, $d$ and $w=v$ (\cref{lem:weights}). They precede $T$ and $m$,
every $a\in[0,+\infty]$ is $\sum_{k\in T}w_k$ for some $T\subseteq\N$ (\cref{lem:weights}), and
\eqref{eq:one-choice} gives both formulas on the chain of $T$. The pair $(X,\mu)$ is essentially free
by \eqref{eq:freeness}. For $m>0$ and $n=md$, $\first n(X)$ is a closed shift-invariant additive group,
a continuous image of the compact $X$, and $(\first n)_*\mu$ gives it full mass and is invariant under
translation by $\first n(y)$, $y\in X$; \eqref{eq:freeness} makes this Haar system essentially free.
\Cref{thm:range} takes $(X,\mu)$ and, for $a\in[0,+\infty]$, the chain of a $T$ with
$\sum_{k\in T}w_k=a$; \cref{thm:sums} takes, for $m>0$, the system
$(\first{md}(X),(\first{md})_*\mu)$ and, for $T\subseteq\N$, the chain of $T$.
\end{proof}

\section{A finite alphabet for the prescribed sequence}\label{sec:phase}


This section prepares the proof of \cref{thm:sequences}. As $\theta^{p^b}\pos s=\pos{st^{p^b}}$
(\cref{lem:twist}), the chain read at $b$ restricts on the position $\pos s(B)$, $s=a^{p^n}$, to the groups
of \cref{prop:depth-chain} at the depth of $a^{p^n}t^{p^b}$, so one depth function on these grid points
serves all $b$. A finite word reads the phase of a position, and the phase selects one class for all
components.

We keep the notation $E$, $D=B*E$, $\eta$, $\pos s$, $r$, $u$, $(A_j)$ of \cref{sec:chains}, the group
$M_D$ of \cref{sec:hosts} and the twist $\theta$ of \cref{lem:twist}, write $b^\delta_j(s)$ for
$b_j(s)$ built from $\delta\colon E\to\bar\N=\N\cup\{\infty\}$, and put $Q=p^2$. Give $\bar\N$ its
one-point compactification topology. Let $\psi\colon D\to\Z$ send $d$ to the exponent sum of $a$ in
$\eta(d)$, $P(n)=p^n$ for $n\in\N$ and $P(\infty)=0$. For a family $T=(T_b)_{b\in\N}$ of subsets of
$\N$ put
\[
G_T=(\{\infty\}\times\bar\N)\cup(\bar\N\times\{\infty\})\cup\{(n,b)\in\N^2:n\in T_b\},
\]
and let $\delta_T(s)=0$ if $s=a^{P(x)}t^{P(y)}$ for some $(x,y)\in G_T$ and $\delta_T(s)=\infty$
otherwise. For subgroups $R_j\le D$ put $\widehat R_j=\{d\in R_j:Q^j\mid\psi(d)\}$ and
$R^{(m)}_j=\theta^{-m}(\widehat R_j)$.

\needspace{10\baselineskip}
\begin{proposition}\label{prop:twisted-chains}
Let $T$ be as above, $(R_j)_{j\in\N}$ subgroups of $D$ and $m\in\N$.
\begin{enumerate}
\item[(a)] If $i\in\N$, $s\in E$ and $\delta_T(s)\ge i$, there is $j$ with $\delta_T(sx)\ge i$ for all
$x\in A_j$. For $n,b\in\N$, $\delta_T(a^{p^n}t^{p^b})$ is $0$ if $n\in T_b$ and $\infty$ otherwise.
\item[(b)] If $R$ is a residual chain, so are $\widehat R$ and $R^{(m)}$. If every $R_j$ is normal of
index a power of $p$, then $\widehat R_j$ and $R^{(m)}_j$ have index a power of $p$. For $d\in R^{(m)}_j$,
$Q^j\mid\psi(d)$.
\item[(c)] Let $\delta\colon E\to\bar\N$ and suppose $\pos s^{-1}(R_j)=N_{j+2}\cap K_{b^\delta_j(s)}$ for
all $j$ and $s$. Then $\pos s^{-1}(R^{(m)}_j)=N_{j+2}\cap K_{b^\delta_j(st^m)}$ for all $j$ and $s$, and
for every $k\in\N$ and all large $j$, $\pos 1(u(a))^n\notin R^{(m)}_j$ for $0<n<k$.
\item[(d)] Let $R$ be a residual chain. If $\eta(R_j)\subseteq A_j$ for all $j$, then $R^{(m)}$
separates $M_D$. If for every $s$ each $d$ lying in $\pos s(B)R_j$ for all $j$ lies in $\pos s(B)$,
then $R^{(m)}$ separates $\pos s(B)$ for every $s\in E$.
\item[(e)] $\idx D{M_D}$ is infinite, $\psi(a)=1$, and $\pos s(B)\subseteq M_D\cap\ker\psi$ for all $s$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $p\ge2$, $\chi(x,y)=a^{P(x)}t^{P(y)}$ is injective on $\bar\N^2$, as $P$ is injective and
$\chi(x,y)$ has exponent sums $P(x)$ in $a$ and $P(y)$ in $t$; this gives the values at $a^{p^n}t^{p^b}$.
For the first assertion let $i\ge1$, so $\delta_T(s)=\infty$, and suppose $sx_j=\chi(q_j)$ with
$x_j\in A_j$, $q_j\in G_T$ for every $j$. The complement of $G_T$ consists of isolated points of $\N^2$,
so $G_T$ is closed in the compact space $\bar\N^2$. As $g^{p^n}\in A_k$ once $p^n\ge\idx E{A_k}$, the
identity $\chi(x,y)^{-1}\chi(x',y')=t^{-P(y)}a^{P(x')-P(x)}t^{P(y)}\,t^{P(y')-P(y)}$ and normality make
$\{q':\chi(q)^{-1}\chi(q')\in A_k\}$ a neighbourhood of $q$. For a cluster point $q\in G_T$ of $(q_j)$
and each $k$, some $j\ge k$ has $q_j$ in it, so $\chi(q)^{-1}s=\chi(q)^{-1}(sx_j)x_j^{-1}\in A_k$; as
$\bigcap_kA_k=1$, $s=\chi(q)$, a contradiction.

(b) The kernel of $\psi$ modulo $Q^j=p^{2j}$ is normal of index dividing $p^{2j}$ and decreases in $j$;
intersection and preimage under $\theta^m$ keep the chain axioms and $p$-power indices. As $\theta$ fixes $E$ and $\eta\pos t=1$, $\eta\theta=\eta$ and $\psi\theta^m=\psi$, so $\theta^{-m}$ preserves
each kernel.

(c) By \cref{lem:twist} $\theta^m\pos s=\pos{st^m}$, and $\psi\pos s=0$ as $\eta\pos s=1$; this gives
the restriction. For $0<n<k$, $a^n\ne1$; as $r$ fixes $a$, $a^n\in u^{-1}(N_{j+2})$ would give $a^n\in A_j$, so by nesting and $\bigcap_jA_j=1$ (\cref{prop:depth-chain}) no $u(a^n)$ lies in $N_{j+2}$ for large $j$, and $\pos1(u(a^n))\notin R^{(m)}_j$ by the restriction at $s=1$.

(d) If $d\notin M_D$ lies in $M_D\vee R^{(m)}_j$ for infinitely many $j$, then by nesting for all
$j$, and by normality $d=xy$ with $\eta(x)\in\langle a\rangle$, $\theta^my\in R_j$; so
$\eta(d)=\eta(x)\eta(\theta^my)\in\langle a\rangle A_j$ for every $j$, and $\eta(d)\in\langle a\rangle$ by
\cref{prop:depth-chain}. For a position, $d=\pos s(x)y$ gives $\theta^md\in\pos{st^m}(B)R_j$ for all
$j$, so $\theta^md\in\pos{st^m}(B)=\theta^m\pos s(B)$.

(e) As in \cref{prop:depth-chain}(b), the cosets $t^kM_D$ are distinct since $\eta(t^{l-k})\in\langle a\rangle$ forces $l=k$; the rest follows from $\eta\pos s=1$.
\end{proof}

For $z$ in the ring $\Zp$ of $p$-adic integers and $J\in\N$ let $[z]_J\in\{0,\dots,Q^J-1\}$ be the residue of $z$
modulo $Q^J$. A class is a pair $\kappa=(m,l)\in\N^2$ with $0<l<Q$, and $z$ lies in $\kappa$ if
$[z]_{m+1}=lQ^m$. If $z\ne0$, $\dig(z)$ is the lowest nonzero base-$Q$ digit of $[z]_J$ for the least $J$
with $[z]_J\ne0$; and $\dig(0)=1$.

\begin{lemma}\label{lem:decoding}
\begin{enumerate}
\item[(a)] Every class is clopen in $\Zp$; each $z$ lies in at most one class, and in some class if and
only if $z\ne0$; and $1\le\dig(z)<Q$.
\item[(b)] Let $J\in\N$, $z,z'\in\Zp$ and $w,w'\colon\N\to\N$ with $w(n)=\dig(z+n)$ for every $n<Q^J$ with $z+n\ne0$, and $w'$ likewise for $z'$. If $w(n)=w'(n)$ for all $n<Q^J$, then $[z]_J=[z']_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Classes are fibres of the locally constant maps $[\cdot]_{m+1}$; reducing the longer residue separates two classes of one $z$, a class forces $[z]_{m+1}\ne0$, and for $z\ne0$ the lowest nonzero digit of the first nonzero $[z]_J$ gives its class. The bounds on $\dig$ hold by definition.
(b) For $J=0$ both residues are $0$. If $x=[z]_J\ne x'=[z']_J$, let $k<J$ be the lowest place where they differ and add the common correction $n_0<Q^k$ clearing the lower digits: $x+n_0=Q^ky$, $x'+n_0=Q^ky'$ with $y\not\equiv y'\pmod Q$. As $Q\ge3$, some $e<3$ makes $y+e$ and $y'+e$ both nonzero modulo $Q$. At $n=n_0+eQ^k<Q^J$, $x+n=Q^k(y+e)$, so $z+n\ne0$ and the readings are forced, $w(n)=(y+e)\bmod Q$ and $w'(n)=(y'+e)\bmod Q$, and they differ although $w(n)=w'(n)$.
\end{proof}

Let $\Gamma$ be a group, $M\le\Gamma$, $\psi\colon M\to\Z$ a
homomorphism, $\Lambda$ a set, $A$ an abelian group, and for $i\in\Lambda$ and every class $\kappa$ let
$L_{i\kappa}\le\Gamma$ and $Y_{i\kappa}$ an additive subgroup of $A^{L_{i\kappa}}$. Let $X_*$ be the set
of $x=(r,y)\colon\Gamma\to\Fin Q\times A^\Lambda$ for which there is $z\colon\Gamma\to\Zp$ with
\[
z(gm)=z(g)+\psi(m)\ (m\in M),\qquad r(gm)=r(g)\ (m\in\ker\psi),\qquad r(g)=\dig(z(g))\text{ if }z(g)\ne0,
\]
and $(l\mapsto y(gl)_i)\in Y_{i\kappa}$ whenever $z(g)$ lies in $\kappa$, for all $g\in\Gamma$.

\begin{proposition}\label{prop:marker-system}
\begin{enumerate}
\item[(a)] $X_*$ is shift-invariant, and closed if $A$ is a topological space in which every
$Y_{i\kappa}$ is closed.
\item[(b)] Let $\Gamma$ and $\Lambda$ be countable, $A$ finite and discrete, $L_{i\kappa}\le\ker\psi$ and
$Y_{i\kappa}$ closed for all $i,\kappa$. Let $\mathcal P$ be the closed subgroup
\[
\mathcal P=\bigl\{(u,v):\ u\colon\Gamma\to\Zp,\ v_{i\kappa}\colon\Gamma\to A,\ u(gm)=u(g)\ (m\in M),\
(l\mapsto v_{i\kappa}(gl))\in Y_{i\kappa}\ \text{for all }g,i,\kappa\bigr\},
\]
and $\nu$ the probability of (H1) after \cref{lem:standard-facts} with $\nu(\mathcal P)=1$ invariant
under translation by $\mathcal P$. Write $g=r_M(g)\ell(g)$ with $r_M(g)$ a fixed representative of
$gM$, put $z_0(g)=\psi(\ell(g))$, $z=u+z_0$ and
\[
\Phi(u,v)(h)=\bigl(\dig(z(h)),(v_{i\kappa}(h))_{i\in\Lambda}\bigr)\qquad\text{if }z(h)\text{ lies in }\kappa,
\]
with $0$ in place of $v_{i\kappa}(h)$ if $z(h)$ lies in no class. Then $\mu_*=\Phi_*\nu$ is a
probability with $\mu_*(X_*)=1$ and $(\shift g)_*\mu_*=\mu_*$ for all $g\in\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Shifting $x$ and $z$ together preserves the conditions. The pairs $(z,x)$ satisfying them form a
closed set: the phase and kernel equalities are closed; the digit condition says that $r(g)$ is the
lowest nonzero digit of $[z(g)]_J$ whenever $[z(g)]_J\ne0$, for every $J$, through continuous maps to
discrete spaces; a class condition is the union of a clopen complement and a preimage of $Y_{i\kappa}$.
Projection along the compact factor $\Zp^\Gamma$ keeps it closed.

(b) As $\ell(gm)=\ell(g)m$, $z_0(gm)=z_0(g)+\psi(m)$, so for $(u,v)\in\mathcal P$, $z$ witnesses
$\Phi(u,v)\in X_*$. The phase $z$, and therefore the marker $\dig(z)$, is constant on each right
translate by $\ker\psi$. If $z(h)$ belongs to $\kappa$, then $z(hl)=z(h)$ for $l\in L_{i\kappa}$, so
the entire $i$-th data name on $hL_{i\kappa}$ is $v_{i\kappa}(h\,\cdot)\in Y_{i\kappa}$. Each
coordinate of $\Phi$ is measurable, the level sets of $\dig$ being countable unions of fibres of
$[\cdot]_J$, with $0$ added at the value $1$, and the classes countably many clopen sets; so $\mu_*$ is a
probability with $\mu_*(X_*)\ge\nu(\mathcal P)=1$. With $S_g$ shifting both parameters,
\[
\shift g\Phi(q)=\Phi\bigl(S_gq+(z_0(g^{-1}\cdot)-z_0,0)\bigr),
\]
where the correction lies in $\mathcal P$ by the phase law and $S_g$ is a continuous additive
automorphism with $S_g\mathcal P=\mathcal P$. By uniqueness (H2) after \cref{lem:standard-facts},
$(S_g)_*\nu=\nu$, and translation by the correction preserves $\nu$; hence $(\shift g)_*\mu_*=\mu_*$.
\end{proof}

For $L\le\Gamma$, $N\le\Gamma$ and $Z\subseteq A^L$ let $\Fix_NZ$ be the set of $y\in Z$ with
$y(nl)=y(l)$ for $n\in L\cap N$, $l\in L$; for finite $W\subseteq L$ and $P\le A^W$ let $Z(L,W,P)$ be the
set of $y\colon L\to A$ with $(w\mapsto y(lw))\in P$ for every $l\in L$. The next proposition is proved in
\cref{sec:upper,sec:lower}.

\begin{proposition}\label{prop:weighted}
In \cref{prop:marker-system}(b) let $\Lambda$ be finite, $A=\F_p^{\Fin d}$ with $d\in\N$, and let every
$Y_{i\kappa}$ be invariant under $y\mapsto y(l_0\,\cdot)$, $l_0\in L_{i\kappa}$. Assume:
\begin{enumerate}
\item[(i)] (finite type) $Y_{i\kappa}\subseteq Z_{i\kappa}=Z(L_{i\kappa},W_{i\kappa},P_{i\kappa})$ for
finite $W_{i\kappa}\subseteq L_{i\kappa}$ and $P_{i\kappa}\le A^{W_{i\kappa}}$;
\item[(ii)] (phases) $\sigma,\cord\in M$ with $\psi(\sigma)=1$ and $\psi(\cord)=0$;
\item[(iii)] (chain) $c$ is a sequence of normal subgroups of finite index of $\Gamma$ with
$\idx{\langle\cord\rangle}{\langle\cord\rangle\cap c_j}\to\infty$, $Q^j\mid\psi(m)$ for
$m\in M\cap c_j$, $\idx\Gamma M$ infinite, and $c$ separates $M$ and every $L_{i\kappa}$;
\item[(iv)] (local models) $C_{ji\kappa}\le A^{L_{i\kappa}}$ are finite and invariant under
$y\mapsto y(l_0\,\cdot)$, satisfy $\Fix_{c_j}C_{ji\kappa}=C_{ji\kappa}$, and for every finite
$F\subseteq L_{i\kappa}$ the restrictions to $F$ of $C_{ji\kappa}$ and of $Y_{i\kappa}$ coincide for
large $j$;
\item[(v)] (rates) with $I_{ji\kappa}=\idx{L_{i\kappa}}{L_{i\kappa}\cap c_j}$ and the real logarithm,
$\log\#C_{ji\kappa}/I_{ji\kappa}\to\gamma_{i\kappa}$ and
$\log\#\Fix_{c_j}Z_{i\kappa}/I_{ji\kappa}\to\gamma_{i\kappa}$ in $\R$ as $j\to\infty$.
\end{enumerate}
Then $0\le\gamma_{i\kappa}\le d\log p$ for all $i$ and $\kappa$. With $\Kcl J$ the set of classes
$(m,l)$ with $m<J$, the sums $S_J=\sum_{i\in\Lambda}\sum_{(m,l)\in\Kcl J}\gamma_{i(m,l)}Q^{-m-1}$ are
nondecreasing in $J$ and at most $\card\Lambda\,d\log p$, and there is $s\in\R$ with $S_J\to s$ and
$\hmeas{\mu_*}c=\htop{X_*}c=s$.
\end{proposition}

\section{The two counts}\label{sec:bounds}

\subsection{The topological cost of a visible class}\label{sec:upper}


This subsection proves the upper half \eqref{eq:upper-bound} of \cref{prop:weighted}, and
\cref{sec:lower} completes the proof. We write $x=(x_M,x_D)$ and $\phi=(\phi_M,\phi_D)$ for the marker
and data parts of maps to $\Fin Q\times A^{\Lambda}$, and $b=Q^J$ for $J\in\N$.

\subsubsection{A class in a legal word}\label{subsec:upper-densities}

Let $N\le\Gamma$ have finite index $n$, $V=\Gamma/N$, $\sigma\in\Gamma$, $\phi_M\colon V\to\Fin Q$ and
$J\in\N$. The marker word at $v\in V$ is $t_v(r)=\phi_M(\sigma^{-r}v)$, $r\in\N$. The point $v$ is legal
if some $z\in\Zp$ satisfies $t_v(r)=\dig(z+r)$ for every $r<b$ with $z+r\ne0$; by
\cref{lem:decoding}(b) the residue of $z$ modulo $b$ is then the same for all such $z$, and we call it
$\zeta(v)\in\Z/b\Z$. For $\kappa=(m,l)\in\Kcl J$ let $S_\kappa$ be the set of legal $v$ whose least
nonnegative representative of $\zeta(v)$ is congruent to $lQ^m$ modulo $Q^{m+1}$, and let $R$ be the set
of $v$ in no $S_\kappa$, $\kappa\in\Kcl J$.

\begin{lemma}\label{lem:class-densities}
Let $B\subseteq V$ be such that for every $v\notin B$ the points $v$ and $\sigma^{-1}v$ are legal and
$\zeta(\sigma^{-1}v)=\zeta(v)+1$. Then for every $(m,l)\in\Kcl J$
\begin{equation}\label{eq:densities}
Q^{m+1}\#S_{(m,l)}\le n+b(b+1)\#B,\qquad b\,\#R\le n+b(b+2)\#B .
\end{equation}
\end{lemma}

\begin{proof}
For $r\in\Z/b\Z$ let $N_r$ be the number of $v\notin B$ with $\zeta(v)=r$. The injective map
$v\mapsto\sigma^{-1}v$ sends these points to legal points of residue $r+1$, so $N_r\le N_{r+1}+\#B$ and
$N_r\le N_{r+k}+k\#B$ for all $k$; summing over $0\le k<b$ and using $\sum_{r'}N_{r'}\le n$ gives
$bN_r\le n+b^2\#B$, hence $b\,\#\{v\text{ legal}:\zeta(v)=r\}\le n+b(b+1)\#B$. A class $(m,l)$ with
$m<J$ contains at most $Q^{J-m-1}$ residues modulo $b$, as $r\mapsto\lfloor r/Q^{m+1}\rfloor$ is
injective on them, which gives the first bound. A point $v\notin B$ with $\zeta(v)\ne0$ lies in
$S_\kappa$ for the class $\kappa$ of $\zeta(v)$, whose level $m$ is the place of the lowest nonzero
base-$Q$ digit, so $m<J$. Hence $R\subseteq B\cup\{v\text{ legal}:\zeta(v)=0\}$, which gives the
second bound.
\end{proof}

For $L\le\Gamma$, a finite $W\subseteq L$ and $P\le A^W$ define the additive map
\[
\rho\colon A^V\longrightarrow(A^W/P)^V,\qquad \rho(f)(v)=(f(w^{-1}v))_{w\in W}+P .
\]
Its kernel $K_N(L,W,P)$ is $\mathcal E_N(\Co_LZ)$ for the invariant shift $Z=Z(L,W,P)$, since the
pattern at $l$ of $l'\mapsto\phi(l'^{-1}u)$ is $(\phi(w^{-1}l^{-1}u))_{w\in W}$; so for $N$ normal,
\cref{lem:orbit-names}(a),(b) give $\log\#K_N(L,W,P)/n=\log\#\Fix_NZ/\idx L{L\cap N}$.

\subsubsection{Supported kernels}\label{subsec:upper-kernels}

\begin{lemma}\label{lem:supported-kernel}
Let $p$ be prime, $d\in\N$, $V$ a finite group and $K\le(\F_p^{\Fin d})^V$ an additive subgroup with
$f(\cdot\,c)\in K$ for all $f\in K$ and $c\in V$. For $S\subseteq V$ let $K[S]$ be the set of $f\in K$
vanishing off $S$. Then
\begin{equation}\label{eq:supported-kernel}
\card{K[S]}^{\card V}\le\card K^{\card S}.
\end{equation}
\end{lemma}

\begin{proof}
Let $K'$ be $K$ viewed as an $\F_p$-subspace of the functions on $V\times\Fin d$, and $K'[S]$ the
subspace of the elements of $K'$ supported on $S\times\Fin d$; then $\#K=p^{\dim K'}$ and
$\#K[S]=p^{\dim K'[S]}$. Call a set of coordinates determining if every $f\in K'$ vanishing on it is
zero, and choose a determining set $I$ of least size. Restriction to $I$ is injective on $K'$, so
$\dim K'\le\card I$. If $\dim K'<\card I$, a nonzero linear form $g$ on $\F_p^I$ vanishes on the image
of $K'$, and $g(\ind{\{x\}})\ne0$ for some $x\in I$; an $f\in K'$ vanishing on $I\setminus\{x\}$ has
restriction $f(x)\ind{\{x\}}$, so $f(x)g(\ind{\{x\}})=0$ and $I\setminus\{x\}$ is determining, against
minimality. Hence $\card I=\dim K'$. For $c\in V$, $f\mapsto f(\cdot\,c)$ preserves $K'$, so an element
$f$ of $K'[S]$ vanishing at the points $(vc,t)$ with $(v,t)\in I$ and $vc\in S$ is zero, since
$f(\cdot\,c)$ then vanishes on $I$; thus $\dim K'[S]\le\#\{(v,t)\in I:vc\in S\}$. Summing over $c$, each
$(v,t)$ is counted $\card S$ times, so $\card V\dim K'[S]\le\card S\dim K'$; exponentiate to base $p$.
\end{proof}

For $N$ normal of finite index, $V=\Gamma/N$ is a group and $(gv)u=g(vu)$, so
$\rho(f(\cdot\,u))(v)=\rho(f)(vu)$ and $K=K_N(L,W,P)$ satisfies the hypothesis of
\cref{lem:supported-kernel}; thus $\card{K[S]}\le\exp(\card S\log\card K/n)$. Let $0<\delta\le1/2$ and
$q=\card{(A^W/P)\times A}$. The additive map
$f\mapsto(v\mapsto(\rho(f)(v),\ind{V\setminus S}(v)f(v)))$ has kernel $K[S]$, and on functions vanishing
off $S$ it is nonzero exactly where $\rho(f)$ is. By \cref{lem:residual-counts}(b) the functions
vanishing off $S$ whose residual is nonzero at at most $\delta n$ points number at most
\begin{equation*}
e^{n\Hb(\delta)}\,q^{\lfloor\delta n\rfloor}\,\card{K[S]}
\le e^{n\Hb(\delta)}\,q^{\lfloor\delta n\rfloor}\exp\bigl(\card S\log\card K/n\bigr).
\end{equation*}

\subsubsection{Counting markers and masked data}\label{subsec:upper-count}

\begin{lemma}\label{lem:marker-count}
In the setting of \cref{prop:marker-system} let $p$ be prime, $\Lambda$ finite, $A=\F_p^{\Fin d}$,
$L_{i\kappa}\le\ker\psi$ and $Y_{i\kappa}\subseteq Z(L_{i\kappa},W_{i\kappa},P_{i\kappa})$ for finite
$W_{i\kappa}\subseteq L_{i\kappa}$ and $P_{i\kappa}\le A^{W_{i\kappa}}$, and let $\sigma,\cord\in M$ with
$\psi(\sigma)=1$ and $\psi(\cord)=0$. Let $N$ be a normal subgroup of $\Gamma$ of finite index $n$,
$J\in\N$, $0<\delta\le1/2$, $C=b(b+2)$, $T$ the number of orbits of $\langle\cord\rangle$ on $\Gamma/N$,
$q_{i\kappa}=\card{(A^{W_{i\kappa}}/P_{i\kappa})\times A}$, $K_{i\kappa}=K_N(L_{i\kappa},W_{i\kappa},
P_{i\kappa})$ and
\[
W_J=\{1,\cord\}\cup\{\sigma^r:0\le r\le b\}\cup\bigcup_{i\in\Lambda,\ (m,l)\in\Kcl J}
\{w\sigma^r:w\in W_{i(m,l)},\ 0\le r\le b\}.
\]
Then $\#\Tmic{X_*}N{W_J}\delta\le e^{E}$, where
\begin{multline*}
E=n\Hb(\delta)+(T+\delta n)\log Q\\
+\sum_{i\in\Lambda}\Bigl[\sum_{(m,l)\in\Kcl J}\Bigl(n\Hb(\delta)+\delta n\log q_{i(m,l)}
+\frac{1+C\delta}{Q^{m+1}}\log\card{K_{i(m,l)}}\Bigr)+\frac{(1+C\delta)n}{Q^J}\log(p^d)\Bigr].
\end{multline*}
\end{lemma}

\begin{proof}
For a model $\phi$ let $B_0$ be the set of $v\in V=\Gamma/N$ at which $\name{W_J}\phi v\ne\restr x{W_J}$
for every $x\in X_*$, so that $\phi\in\Tmic{X_*}N{W_J}\delta$ means $\#B_0\le\delta n$. Let $v\notin B_0$
and let $x\in X_*$ satisfy $\restr x{W_J}=\name{W_J}\phi v$, with a phase function $z$ as in the
definition of $X_*$. Then $z(\sigma^k)=z(1)+k$ since $\psi(\sigma)=1$, and for $k\in\{0,1\}$ and $r<b$,
\[
t_{\sigma^{-k}v}(r)=\phi_M(\sigma^{-k-r}v)=x_M(\sigma^{k+r})=\dig(z(1)+k+r)\quad\text{if }z(1)+k+r\ne0 .
\]
Hence $v$ and $\sigma^{-1}v$ are legal and $\zeta(\sigma^{-1}v)=\zeta(v)+1$, and \cref{lem:class-densities}
applies with $B=B_0$. Moreover $\phi_M(\cord^{-1}v)=x_M(\cord)=x_M(1)=\phi_M(v)$, because the marker of
$x$ is constant on the cosets of $\ker\psi$.

First the markers. The set of $v$ with $\phi_M(\cord^{-1}v)\ne\phi_M(v)$ lies in $B_0$. Choose one point
in each $\langle\cord\rangle$-orbit; every $v$ is $\cord^{-k}t$ for a chosen $t$ and some $k\in\N$. A map
$f\colon V\to\Fin Q$ is determined by its change set $\{v:f(\cord^{-1}v)\ne f(v)\}$, its values at the
chosen points and its values at $\cord^{-1}v$ for $v$ in the change set, by induction on $k$ along each
orbit. Change sets of at most $\delta n$ elements number at most $e^{n\Hb(\delta)}$
(\cref{lem:residual-counts}(a)), so the markers of models number at most
$e^{n\Hb(\delta)}Q^{T+\lfloor\delta n\rfloor}\le e^{n\Hb(\delta)+(T+\delta n)\log Q}$.

Now fix the marker $\phi_M$ of a model $\phi_0$; this fixes $S_\kappa$ and $R$. For a model $\phi$ with
this marker, $i\in\Lambda$ and $\kappa\in\Kcl J$ put $f_{i\kappa}(u)=\phi_D(u)_i$ for $u\in S_\kappa$ and
$f_{i\kappa}(u)=0$ otherwise, and let $\rho_{i\kappa}$ be the map $\rho$ of
$(L_{i\kappa},W_{i\kappa},P_{i\kappa})$. We claim $\rho_{i\kappa}(f_{i\kappa})(v)=0$ for $v\notin B_0$.
With $x,z$ as above, for $w\in W_{i\kappa}$ and $r<b$ the element $h=\sigma^{-r}w\sigma^r$ lies in $M$
with $\psi(h)=\psi(w)=0$, so $t_{w^{-1}v}(r)=x_M(w\sigma^r)=x_M(\sigma^rh)=x_M(\sigma^r)=t_v(r)$. Thus
$w^{-1}v$ and $v$ have the same marker word, and $w^{-1}v\in S_\kappa$ if and only if $v\in S_\kappa$. If
$v\notin S_\kappa$ the pattern is $0\in P_{i\kappa}$. If $v\in S_\kappa$, then $z(1)$ lies in $\kappa$,
so $(x_D(l)_i)_{l\in L_{i\kappa}}\in Y_{i\kappa}\subseteq Z_{i\kappa}$, and
$f_{i\kappa}(w^{-1}v)=\phi_D(w^{-1}v)_i=x_D(w)_i$ for $w\in W_{i\kappa}$; the pattern lies in
$P_{i\kappa}$.

Send $\phi$ to the family of the $f_{i\kappa}$ and of the restrictions $\restr{\phi_D(\cdot)_i}R$. This is
injective, since a point of $S_\kappa$ reads $\phi_D(u)_i=f_{i\kappa}(u)$ and the other points lie in
$R$. Each $f_{i\kappa}$ vanishes off $S_\kappa$ and its residual vanishes off $B_0(\phi)$, so
\cref{subsec:upper-kernels} bounds its number of choices by
$e^{n\Hb(\delta)}q_{i\kappa}^{\delta n}\exp(\#S_\kappa\log\card{K_{i\kappa}}/n)$. By \eqref{eq:densities}
for $\phi_0$ and $b(b+1)\le C$, $\#S_{(m,l)}\le(1+C\delta)n/Q^{m+1}$ and $\#R\le(1+C\delta)n/Q^J$, and
$\log\card{K_{i\kappa}}\ge0$ since $0\in K_{i\kappa}$; the restrictions to $R$ have at most
$(p^d)^{\#R}$ choices for each $i$. Multiplying gives $e^E$.
\end{proof}

In the setting of \cref{prop:weighted} let $N=c_j$, $n=n_j=\idx\Gamma{c_j}$, divide $E$ by $n_j$ term by term and let
$j\to\infty$. Each orbit of $\langle\cord\rangle$ on $\Gamma/c_j$ has as many points as the order of
$\cord$ modulo $c_j$, so $T/n_j$ is at most the inverse of that order and tends to $0$; and
$\log\card{K_{i\kappa}}/n_j\to\gamma_{i\kappa}$ by the remark before \cref{subsec:upper-kernels} and (v).
Hence $E/n_j\to F(\delta)$, where $F(\delta)$ arises from $E/n$ by replacing $T/n$ with $0$ and
$\log\card{K_{i\kappa}}/n$ with $\gamma_{i\kappa}$. Taking $W=W_J$ in \cref{def:entropies},
\cref{lem:marker-count} gives $\htop{X_*}c\le\limsup_j\log\#\Tmic{X_*}{c_j}{W_J}\delta/n_j\le F(\delta)$
for every $\delta\in(0,1/2]$. Since $F$ is continuous and $\Hb(0)=0$, letting $\delta\to0$ gives for
every $J\in\N$
\begin{equation}\label{eq:upper-bound}
\htop{X_*}c\le\sum_{i\in\Lambda}\Bigl(\sum_{(m,l)\in\Kcl J}\frac{\gamma_{i(m,l)}}{Q^{m+1}}
+\frac{\log(p^d)}{Q^J}\Bigr)=S_J+\frac{\card\Lambda\log(p^d)}{Q^J}.
\end{equation}

\subsection{The law and the number of visible names}\label{sec:lower}


This subsection proves $S_J\le\hmeas{\mu_*}c$ for every $J$ and completes the proof of
\cref{prop:weighted}.

We work in the setting of \cref{prop:marker-system} with $p$ prime and $A=\F_p^{\Fin d}$. Let $N$ be
a subgroup of $\Gamma$, $V=\Gamma/N$, $n=\#V$ when $V$ is finite,
$j,J\in\N$, $W\subseteq\Gamma$ finite and $C_{i\kappa}\le A^{L_{i\kappa}}$ additive subgroups for
$i\in\Lambda$, $\kappa\in\Kcl J$. Let $\mathcal O$ be the set of $M$-orbits in $V$, $o=\card{\mathcal O}$,
and for $u\in V$ fix $m_u\in M$ such that $m_uu$ is a fixed representative of the orbit of $u$. For a
subgroup $H$ let $r_H(a)$ be a fixed representative of a left coset $a$ of $H$, and write
$g=r_H(g)\ell_H(g)$ with $r_H(g)=r_H(gH)$ and $\ell_H(g)\in H$. For $r\in\Z/Q^j\Z$ let $\bar r\in\Zp$ be
its least nonnegative representative. Let $E_{i\kappa}$ be the additive group of exact models of
$\Co_{L_{i\kappa}}C_{i\kappa}$ on $V$ and $E=(\Z/Q^j\Z)^{\mathcal O}\times\prod_{i,\kappa}E_{i\kappa}$,
$\kappa$ ranging over $\Kcl J$. For $e=(\zeta,y)\in E$ put $z_\zeta(u)=\zeta(Mu)+\psi(m_u)\in\Z/Q^j\Z$
and let $\phi_e(u)\in\Fin Q\times A^\Lambda$ have marker $\dig(\bar z_\zeta(u))$ and $i$-th component
$y_{i\kappa}(u)$ if $\bar z_\zeta(u)$ lies in a class $\kappa\in\Kcl J$, and $0$ otherwise. With
$\mathcal B=\{wM:w\in W\}$ put
\begin{gather*}
D=(\Z/Q^j\Z)^{\mathcal B}\times A^{W\times\Lambda\times\Kcl J},\qquad
R=\{x\in D:(x_{wi\kappa})_{w\in W}\in\mathrm{Pat}_W(Y_{i\kappa})\ \forall i,\kappa\},\\
\delta_v(e)=\bigl((\zeta(Mr_M(a)^{-1}v))_{a\in\mathcal B},(y_{i\kappa}(w^{-1}v))_{w,i,\kappa}\bigr),\qquad
o_v=\bigl((\psi(m_{r_M(a)^{-1}v}))_{a\in\mathcal B},0\bigr)
\end{gather*}
for $v\in V$, so that $\delta_v\colon E\to D$ is additive. The decoder $F\colon D\to(\Fin Q\times
A^\Lambda)^W$ applies the rule defining $\phi_e$ at $w$ to the residue
$s_w(x)=x_{wM}+\psi(\ell_M(w))$ and the data $(x_{wi\kappa})_{i,\kappa}$; $x$ is good if
$s_w(x)\not\equiv0\pmod{Q^J}$ for every $w\in W$, and $\lambda_W(\pi)=\#\{x\in R:F(x)=\pi\}/\#R$.
The overlap set $\Omega_W\subseteq V\times V$ consists of the $(v,v')$ with
$m\,r_M(w)^{-1}v=r_M(w')^{-1}v'$ for some $w,w'\in W$ and $m\in M$, as in \cref{lem:orbit-names}(f).
We use the conditions:
\begin{enumerate}
\item[(P)] $Q^j\mid\psi(m)$ for every $m\in M\cap N$;
\item[(C)] each $C_{i\kappa}$ is invariant, $\Fix_NC_{i\kappa}=C_{i\kappa}$, and $C_{i\kappa}$ and
$Y_{i\kappa}$ have the same restrictions to $\{\ell_{L_{i\kappa}}(w):w\in W\}$;
\item[(S)] $r_M(a)^{-1}r_M(a')\notin M\vee N$ for distinct $a,a'\in\mathcal B$, and
$r_{L_{i\kappa}}(a)^{-1}r_{L_{i\kappa}}(a')\notin L_{i\kappa}\vee N$ for distinct
$a,a'\in\{wL_{i\kappa}:w\in W\}$, for all $i$ and $\kappa\in\Kcl J$.
\end{enumerate}

\begin{lemma}\label{lem:joint-image}
\begin{enumerate}
\item[(a)] If $N$ is normal, then under (P), $\name W{\phi_e}v=F(\delta_v(e)+o_v)$ for all $e\in E$ and
$v\in V$.
\item[(b)] If $\Lambda$ is finite and every $Y_{i\kappa}$ is invariant, then $o_v\in R$ for every $v$.
\item[(c)] If $N$ is normal and $\Lambda$ and $E$ are finite, then under (C) and (S), $\delta_v(E)=R$
for every $v$.
\item[(d)] Let $N$ be normal, $\Lambda$ and $E$ finite, every $Y_{i\kappa}$ invariant, and assume (P),
(C) and (S). Then
$\#\{e:\delta_v(e)+o_v\in S\}\,\#R=\#E\,\#S$ for every $v$ and $S\subseteq R$. If moreover
$V$ is finite, $L_{i\kappa}\le M$ for all $i,\kappa$ and $(v,v')\notin\Omega_W$, then for all $S_1,S_2\subseteq D$
\[
\#\{e:\delta_v(e)+o_v\in S_1,\ \delta_{v'}(e)+o_{v'}\in S_2\}\,\#E
=\#\{e:\delta_v(e)+o_v\in S_1\}\,\#\{e:\delta_{v'}(e)+o_{v'}\in S_2\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $m\in M$ and $u\in V$, $m_u^{-1}m_{m^{-1}u}m^{-1}\in M$ fixes $u$, hence lies in $N$, so by (P)
\begin{equation}\label{eq:phase-identity}
z_\zeta(m^{-1}u)=z_\zeta(u)+\psi(m).
\end{equation}
As $w^{-1}v=\ell_M(w)^{-1}r_M(w)^{-1}v$, the residue of $\phi_e$ at $w^{-1}v$ is $s_w(\delta_v(e)+o_v)$,
and the data are read from the same coordinates. (b) Zero data are coset patterns.
(c) The data coordinates of $\delta_v(e)$ are coset patterns of $C_{i\kappa}$ on $W$ by
\cref{lem:orbit-names}(e), and these are the coset patterns of $Y_{i\kappa}$ by (C) and
\cref{lem:orbit-names}(d). Conversely, if $m\,r_M(a)^{-1}v=r_M(a')^{-1}v$ with $m\in M$, then
$r_M(a)^{-1}r_M(a')\in NM=M\vee N$ by normality, so by (S) the points $r_M(a)^{-1}v$, $a\in\mathcal B$,
lie in distinct $M$-orbits and $\zeta$ can be prescribed on them; the data are prescribed by
\cref{lem:orbit-names}(e), whose hypothesis follows from (S) and \cref{lem:orbit-names}(c). (d) The same argument applied to the points of both roots gives
$(\delta_v,\delta_{v'})(E)=R\times R$: a coincidence of orbits between the two roots is excluded by
$(v,v')\notin\Omega_W$, also for the subgroups $L_{i\kappa}\le M$, since $r_L(w)^{-1}u$ and
$r_M(w)^{-1}u$ differ by an element of $M$ independent of $u$. Since $o_v\in R=\delta_v(E)$ by (b) and
(c), and the fibres of an additive map are translates of its kernel, $\delta_v(e)+o_v$ is uniform on
$R$ and the pair is uniform on $R\times R$, which are the two identities.
\end{proof}

On the side of $\mu_*$, let $\mathcal P$ and $\nu$ be as in \cref{prop:marker-system}(b), and for
$q=(u,y)\in\mathcal P$ let $\eta(q)=\bigl((u(r_M(a))\bmod Q^j)_{a\in\mathcal B},
(y_{i\kappa}(w))_{w,i,\kappa}\bigr)$ and $o_{\mathcal P}=\bigl((z_0(r_M(a))\bmod Q^j)_a,0\bigr)$.

\begin{lemma}\label{lem:law-discrepancy}
\begin{enumerate}
\item[(a)] In \cref{prop:marker-system}(b) let $\Lambda$ be finite, $A=\F_p^{\Fin d}$ with $p$ prime, every
$Y_{i\kappa}$ invariant and $J\le j$. Then
\[
\sum_{\pi\in(\Fin Q\times A^\Lambda)^W}\bigl\lvert\lambda_W(\pi)-\mu_*\{x:\restr xW=\pi\}\bigr\rvert
\le\frac{2\,\#\{x\in R:x\text{ not good}\}}{\#R}.
\]
\item[(b)] Let $N$ be normal and $\Lambda$ and $E$ finite. Under (P) and $J\le j$, for every $v\in V$ at most $\card W\,\#E/Q^J$ elements $e\in E$ have
$\delta_v(e)+o_v$ not good.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $z(g)=u(g)+z_0(g)$ for the phase of $q$. Then $\eta(\mathcal P)=R$: the inclusion holds since
$y_{i\kappa}(w)$ is the value at $\ell_L(w)$ of the $Y_{i\kappa}$-name of $y_{i\kappa}$ at $r_L(w)$, and
the converse by choosing $u$ constant on each coset of $M$ with prescribed residues on $\mathcal B$, zero
elsewhere, and coinduced data with prescribed coset patterns, zero for $\kappa\notin\Kcl J$. Also
$o_{\mathcal P}\in R$, so by (H3) after \cref{lem:standard-facts},
$\nu\{q:\eta(q)+o_{\mathcal P}\in S\}=\#S/\#R$ for $S\subseteq R$. For $q\in\mathcal P$ and $w\in W$ the
phase law gives $z(w)\equiv s_w(x)\pmod{Q^j}$ with $x=\eta(q)+o_{\mathcal P}$. If $x$ is good, the first
nonzero base-$Q$ digit of $z(w)$ and its class, of level $m<J\le j$, depend only on $z(w)$ modulo $Q^j$,
so the output of $q$ on $W$ is $F(x)$. Let $U_\pi$ be the set of $q$ whose output on $W$ is $\pi$, $G$
the set of $q$ with $\eta(q)+o_{\mathcal P}$ good and $\beta=\#\{x\in R:x\text{ not good}\}/\#R$. Then
$\mu_*\{x:\restr xW=\pi\}=\nu(U_\pi\cap G)+\nu(U_\pi\setminus G)$ and
$\nu(U_\pi\cap G)=\#\{x\in R:F(x)=\pi,\ x\text{ good}\}/\#R$, so the $\pi$-th term is at most
$\#\{x\in R:F(x)=\pi,\ x\text{ not good}\}/\#R+\nu(U_\pi\setminus G)$. The sets $U_\pi\setminus G$
partition $\mathcal P\setminus G$, and $\nu(\mathcal P\setminus G)=\beta$, so the sum is at most
$2\beta$.

(b) By $w^{-1}v=\ell_M(w)^{-1}r_M(w)^{-1}v$ and \eqref{eq:phase-identity}, the residue
$s_w(\delta_v(e)+o_v)$ is $z_\zeta(w^{-1}v)
=\zeta(Mw^{-1}v)+\psi(m_{w^{-1}v})$. As $\zeta$ runs over $(\Z/Q^j\Z)^{\mathcal O}$ with the rest of $e$
fixed, this residue takes every value equally often, and exactly $Q^{j-J}$ of the $Q^j$ values are
divisible by $Q^J$; a union over $w\in W$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:fixed-phase-count}
In \cref{prop:marker-system}(b) let $\Lambda$ be finite, $N$ normal with $V$ finite, $A=\F_p^{\Fin d}$
with $p$ prime and every $Y_{i\kappa}$ invariant. Let $J\le j$, $\epsilon>0$ and $P=\card{(\Fin Q\times A^\Lambda)^W}$, and assume
(P), (C), (S), $4\card W/Q^J\le\epsilon$ and $16P^3\card W^2\le\epsilon^2o$.
\begin{enumerate}
\item[(a)] $\#E\le2\,\#\{e\in E:\phi_e\in\Mmic{\mu_*}NW\epsilon\}$.
\item[(b)] If moreover $\sigma\in M$ satisfies $Q^j\mid\psi(\sigma)-1$ and every $C_{i\kappa}$ is finite,
then
\begin{equation}\label{eq:lower-count}
\log\card{\Mmic{\mu_*}NW\epsilon}\ \ge\ \sum_{i\in\Lambda}\ \sum_{\kappa=(m,l)\in\Kcl J}
\frac{n}{Q^{m+1}}\,\frac{\log\#C_{i\kappa}}{\idx{L_{i\kappa}}{L_{i\kappa}\cap N}}-\log2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:joint-image}(a) to (d), applied to $S=\{x\in R:F(x)=\pi\}$, the $W$-name of $\phi_e$ at
every root is $\pi$ for a proportion $\lambda_W(\pi)$ of $e\in E$, and the names at a pair outside
$\Omega_W$ are independent. For $e\in E$ let $S_\pi(e)=\#\{v:\name W{\phi_e}v=\pi\}$. By
\cref{lem:orbit-names}(b),(f), $\#\Omega_W\le n\card W^2\idx M{M\cap N}$ and $o\,\idx M{M\cap N}=n$, so
$\#\Omega_W\,o\le n^2\card W^2$, and \cref{lem:second-moment}(a),(b) bound the number of $e$ with
$\sum_\pi\abs{S_\pi(e)/n-\lambda_W(\pi)}>\epsilon/2$ by
$P^3\#E\,\#\Omega_W/(n\epsilon/2)^2\le4P^3\card W^2\#E/(\epsilon^2o)\le\#E/4$. By
\cref{lem:joint-image}(d) for $S$ the set of $x\in R$ that are not good, and \cref{lem:law-discrepancy}(b),
at most a proportion $\card W/Q^J$ of $R$ is not good, so by \cref{lem:law-discrepancy}(a)
\begin{equation}\label{eq:local-law}
\sum_{\pi}\bigl\lvert\lambda_W(\pi)-\mu_*\{x:\restr xW=\pi\}\bigr\rvert\le\frac{2\card W}{Q^J}
\le\frac\epsilon2 .
\end{equation}
For every other $e$ the triangle inequality gives $\phi_e\in\Mmic{\mu_*}NW\epsilon$, which proves (a).

(b) Write $E=Z\times E'$ with $Z=(\Z/Q^j\Z)^{\mathcal O}$. By (a), averaging over $Z$ yields $\zeta\in Z$
such that the set $G_\zeta$ of $y\in E'$ with $\phi_{(\zeta,y)}\in\Mmic{\mu_*}NW\epsilon$ satisfies
$2\#G_\zeta\ge\#E'$. Fix this $\zeta$ and for $\kappa\in\Kcl J$ let
$V_\kappa=\{u\in V:\bar z_\zeta(u)\in\kappa\}$. Since $\psi$ vanishes on $L_{i\kappa}$,
\eqref{eq:phase-identity} shows that $V_\kappa$ is a union of $L_{i\kappa}$-orbits, each with
$I_{i\kappa}=\idx{L_{i\kappa}}{L_{i\kappa}\cap N}$ elements; let $o_{i\kappa}$ be their number. The
additive map $\rho\colon y\mapsto(\restr{y_{i\kappa}}{V_\kappa})_{i,\kappa}$ satisfies: for
$u\in V_\kappa$ the $i$-th component of $\phi_{(\zeta,y)}(u)$ is $y_{i\kappa}(u)$, so distinct values of
$\rho$ on $G_\zeta$ give distinct models and $\#\rho(G_\zeta)\le\card{\Mmic{\mu_*}NW\epsilon}$. As the
fibres of $\rho$ are kernel translates, $\#\rho(E')\le2\#\rho(G_\zeta)$. By \cref{lem:orbit-names}(a) an
exact model of $\Co_{L_{i\kappa}}C_{i\kappa}$ may be given any member of $C_{i\kappa}$ on each orbit
independently, as $C_{i\kappa}$ is invariant and $\Fix_NC_{i\kappa}=C_{i\kappa}$; hence
$\#\rho(E')\ge\prod_{i,\kappa}\#C_{i\kappa}^{o_{i\kappa}}$. By \eqref{eq:phase-identity} and
$Q^j\mid\psi(\sigma)-1$, $u\mapsto\sigma^{-1}u$ maps $\{z_\zeta=r\}$ injectively into
$\{z_\zeta=r+1\}$ for each $r$; going once around the cycle, all $Q^j$ fibres have $n/Q^j$ elements. For
$\kappa=(m,l)$ with $m<J\le j$ the class contains the $Q^{j-m-1}$ residues $\overline{lQ^m+tQ^{m+1}}$,
$0\le t<Q^{j-m-1}$, so $\#V_\kappa\ge n/Q^{m+1}$ and $o_{i\kappa}\ge n/(Q^{m+1}I_{i\kappa})$. With
$\#C_{i\kappa}\ge1$ this gives \eqref{eq:lower-count}.
\end{proof}

\begin{proof}[Proof of \cref{prop:weighted}]
Each $C_{ji\kappa}$ is a finite group, so $\log\#C_{ji\kappa}\ge0$ and $\gamma_{i\kappa}\ge0$ by (v).
An element of $\Fix_{c_j}Z_{i\kappa}$ is determined by its values on a set of
representatives of the $I_{ji\kappa}$ cosets of $L_{i\kappa}\cap c_j$, so
$\#\Fix_{c_j}Z_{i\kappa}\le(p^d)^{I_{ji\kappa}}$ and $\gamma_{i\kappa}\le d\log p$ by (v).
As $\Kcl J$ increases with $J$, $S_J$ is nondecreasing, and as there are $Q-1$ classes $(m,l)$ for
each $m$ and $\sum_{m<J}(Q-1)Q^{-m-1}\le1$, $S_J\le\card\Lambda\,d\log p$; so $S_J$ converges to some
$s\in\R$.

Fix $J$. Given a finite $W\subseteq\Gamma$ and $\epsilon>0$, choose $J'\ge J$ with
$4\card W/Q^{J'}\le\epsilon$ and apply \cref{lem:fixed-phase-count}(b) with $J'$ in place of $J$, $N=c_j$,
$n=n_j$ and $C_{i\kappa}=C_{ji\kappa}$. Its hypotheses hold for all large $j$: $\sigma$ and (P) by (ii)
and (iii); (C) by (iv), as the restrictions involve finitely many classes $\kappa\in\Kcl{J'}$; (S) by
\cref{lem:orbit-names}(c), as $c$ separates $M$ and each $L_{i\kappa}$ and finitely many cosets are
involved; and the number $o$ of $M$-orbits in $\Gamma/c_j$ tends to infinity by
\cref{lem:orbit-names}(c), since $\Gamma/M$ is infinite. Discarding the
nonnegative terms with $J\le m<J'$ and dividing by $n_j$,
\[
\frac{\log\card{\Mmic{\mu_*}{c_j}W\epsilon}}{n_j}\ge\sum_{i}\sum_{\kappa=(m,l)\in\Kcl J}
\frac{\log\card{C_{ji\kappa}}}{Q^{m+1}I_{ji\kappa}}-\frac{\log2}{n_j}
\]
eventually. The right side tends to $S_J$ by (v), so the limsup of the left side is at least $S_J$;
taking the infima over $\epsilon$ and $W$ gives $S_J\le\hmeas{\mu_*}c$, and letting $J\to\infty$ gives
$s\le\hmeas{\mu_*}c$. By \eqref{eq:upper-bound},
$\htop{X_*}c\le S_J+\card\Lambda\log(p^d)/Q^J$ for every $J$, and the right side tends to $s$. Since
$\mu_*(X_*)=1$ by \cref{prop:marker-system}, \cref{lem:standard-facts} gives
$\hmeas{\mu_*}c\le\htop{X_*}c$. Hence $s\le\hmeas{\mu_*}c\le\htop{X_*}c\le s$.
\end{proof}

\section{Prescribing the sequence}\label{sec:digits}


A class $(m,l)$ enters \cref{prop:weighted} with coefficient $Q^{-m-1}$, $Q=p^2$, so targets are written
in base $Q$, with capped digits. For $x\in\R$ put $r_0=x$,
\[
d_m(x)=\min\bigl(Q-1,\lfloor Q^{m+1}r_m\rfloor\bigr),\qquad r_{m+1}=r_m-d_m(x)\,Q^{-m-1},
\]
with $\lfloor t\rfloor\in\N$ the floor ($0$ for $t<0$), and for $y\in\R$, $i\in\N$ put
$x_i(y)=\min(1,\max(0,y-i))$.

\begin{proof}[Proof of \cref{thm:sequences}]
Fix a prime $p$, the setting of \cref{sec:haar} ($h=p^3$, $q=p^6$) and $D$ with the twist $\theta$ of
\cref{lem:twist}. Put $d=6$ and fix an additive identification $\F_p^d\simeq k$. For the Kazhdan host
let $G$, $\iota$, $\tau$ be $\Gamma$, $\kappa$, $\sigma$ of \cref{lem:twist}; $G$ is countable, being
finitely generated.

Let $L>0$, $c_*=(\log q)\lambda_0/q^2>0$ (\cref{lem:periodic-counts}), $s=\lceil L/c_*\rceil$ and
$\Lambda=\Fin s$. Let $\mathcal K$ be the set of classes $(m,l)$, $m\in\N$, $1\le l<Q$, and fix an
injection $n\colon\Lambda\times\mathcal K\to\N$. For $(i,\kappa)\in\Lambda\times\mathcal K$ let
$L_{i\kappa}=\iota\pos{a^{p^{n(i,\kappa)}}}(B)$ and let $Y_{i\kappa}$, a closed shift-invariant additive
subgroup of the grid shift $Z_{i\kappa}$ over $\F_p^d$, be the transport of $Y_0$
(by \eqref{eq:common-models} and case (a) before \cref{lem:matching-rates}). Let $M=\iota(M_D)$ with the phase
$\psi\circ\iota^{-1}$, for $M_D$ of \cref{sec:hosts} and $\psi$ of \cref{sec:phase}; each
$L_{i\kappa}\le M$ has phase $0$. \Cref{prop:marker-system} gives a closed shift-invariant
$X_*\subseteq(\Fin Q\times(\F_p^d)^\Lambda)^G$ and a shift-invariant probability $\mu_*$ with
$\mu_*(X_*)=1$.

Let $A\colon\N\to[0,L]$. Put $y_b=A_b/c_*\in[0,s]$, $x_{bi}=x_i(y_b)$ and
\[
T_b=\{n(i,(m,l)):\ l\le d_m(x_{bi})\}.
\]
As $n$ is injective, $n(i,(m,l))\in T_b$ if and only if $l\le d_m(x_{bi})$. By
\cref{prop:twisted-chains}(a), $\delta_T$ is a depth function. Apply \cref{prop:depth-chain}(c) to
$\delta_T$ to obtain $R$. By \cref{prop:twisted-chains}(b), $\widehat R$ is a residual normal $p$-chain,
and \cref{lem:twist} supplies its extension: a residual normal $p$-chain $c$ of $G$ with
$\iota^{-1}c=\widehat R$ and $\bigcap_j(\iota(D)\vee c_j)=\iota(D)$.

Fix $b$; $c^{(b)}=(\tau^{p^b})^{-1}c$ is a residual normal $p$-chain, and $\tau^k\iota=\iota\theta^k$ gives
$\iota^{-1}c^{(b)}=(\theta^{p^b})^{-1}\widehat R$, so by \cref{prop:twisted-chains}(c) the restriction of
$c^{(b)}_j$ to $L_{i\kappa}$ has depth $b_j(a^{p^{n}}t^{p^b})$, $n=n(i,\kappa)$: $0$ for all $j$ if
$n\in T_b$, tending to infinity otherwise (\cref{lem:depth-convergence}). \Cref{lem:matching-rates} at
level $0$, so that $C_j=C(D_{j,0})^{L_{i\kappa}}$ for all $j$, gives (iv) of \cref{prop:weighted}, and
both rates in (v) converge to $\gamma_{i\kappa}$, where $\gamma_{i,(m,l)}=c_*$ if $l\le d_m(x_{bi})$ and
$0$ otherwise. \Cref{prop:twisted-chains}(b) to (e) and \cref{lem:transfer}(a) give the other hypotheses
of \cref{prop:weighted}: $\sigma=\iota(a)$ of phase $1$, $\cord=\iota(u(a))$ of phase $0$ with orders
modulo $c^{(b)}_j$ tending to infinity, $\psi\equiv0\bmod Q^j$ on $M\cap c^{(b)}_j$, $G/M$ infinite, and
separation of $M$ and the $L_{i\kappa}$, from separation in $D$ and of $\iota(D)$ by $c^{(b)}$ (the
paragraph after \cref{thm:extension}). The sums $S_J$ of \cref{prop:weighted} converge:
\begin{equation}\label{eq:digits}
\sum_{i\in\Lambda}\ \sum_{(m,l)\in\Kcl J}\gamma_{i,(m,l)}\,Q^{-m-1}\longrightarrow c_*y_b=A_b\qquad(J\to\infty).
\end{equation}
Indeed $\sum_{i<s}x_i(y_b)=y_b$ as $y_b\in[0,s]$. For $x\in[0,1]$ induction gives $0\le r_m\le Q^{-m}$,
since removing the capped digit from $Q^{m+1}r_m\in[0,Q]$ leaves an element of $[0,1]$, so
$\sum_{m<J}d_m(x)Q^{-m-1}=x-r_J\to x$; at level $m$ exactly $d_m(x_{bi})$ values of $l$ are active, so
the inner sum tends to $c_*x_{bi}$. Now \cref{prop:weighted}, whose limit of the sums $S_J$ is $A_b$ by \eqref{eq:digits}, gives
$\hmeas{\mu_*}{c^{(b)}}=\htop{X_*}{c^{(b)}}=A_b$ for every $b$.

For the free host repeat the construction from the beginning with $\Phi$ of \cref{lem:free-host},
$\tau=\theta'$ of \cref{lem:twist}, $d'=6q^2$ with a fixed additive identification $\F_p^{d'}\simeq k^{T_0}$,
$c_*'=(\log q)\lambda_0$, $s'=\lceil L/c_*'\rceil$ and a fixed injection
$n'\colon\Fin s'\times\mathcal K\to\N$. Use $L_{i\kappa}=\Phi^{-1}\pos{a^{p^{n'(i,\kappa)}}}(H)$, a copy
of $H$ as $\Phi(F_r)=\beta^{-1}(H)$, with the recoded subgroups of case (b) of \cref{lem:matching-rates} over
$\F_p^{d'}$, and $M=\Phi^{-1}(M_D)$ with the phase $\psi\circ\Phi$. Form the digit sets from $A_b/c_*'$
and construct the corresponding chain $\widehat R'$ by \cref{prop:depth-chain,prop:twisted-chains}. Set
$c=\Phi^{-1}\widehat R'$. Since $\Phi\theta'=\theta\Phi$, its reading at $b$ is
$\Phi^{-1}R'^{(p^b)}$, and its restriction to the position copy of $H$ is
$D_{j,b_j(a^{p^{n'}}t^{p^b})}$, viewed as a subgroup of $H$. \Cref{lem:transfer}(b) gives residuality,
$p$-power indices, separation of $M$ and the $L_{i\kappa}$, and that $F_r/M$ is infinite. Since
$E\le\Phi(F_r)$ and $u(a)\in H$, the preimages of $a$ and $u(a)$ give the phase generator $\sigma$ and
the order element $\cord$. \Cref{lem:matching-rates} in case (b), \eqref{eq:digits} with $c_*'$ and
\cref{prop:weighted} now give both required entropies.

Finally a sitewise bijection of the alphabet onto $\Fin{n_0}$, $n_0$ its cardinality, keeps $X_*$ closed
and shift-invariant and $\mu_*$ a shift-invariant probability of full mass, and matches models of both
kinds (permuting the summands of the discrepancy), so both entropies are unchanged.
\end{proof}

\section{Open question}\label{sec:open}

Let $p$ be a prime. Is there a finitely generated group $G$ with property (T), or a free group
$G$ of finite rank, with an automorphism $\tau$ such that for every real $L>0$ there are $d\in\N$
and an essentially free Haar system $(X,\mu)$ of $G$ over $\F_p^{\Fin d}$
(\cref{def:haar-system}) such that for every $a\colon\N\to[0,L]$ there is a residual normal
$p$-chain $c$ of $G$ with
$\hmeas{\mu}{(\tau^{p^b})^{-1}c}=\htop{X}{(\tau^{p^b})^{-1}c}=a_b$ for every $b\in\N$?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them; for \cref{def:haar-system} they are the predicate of essentially free Haar systems
over an arbitrary alphabet and the specialisations used in the main theorems. The
declarations are those of batch \texttt{B0175} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, including the files
that it ships from other sources as described below, and of the Lake project
\texttt{papers/P0061/lean} of \cite{li2026math}.

A path such as \texttt{B0175/Statements/Main.lean} denotes the file
\path{batches/B0175/B0175/Statements/Main.lean} of \cite{clarelab2026math} at commit \texttt{\rev},
the commit of the tag \texttt{B0175}, and the names in it are relative to the namespace
\texttt{B0175}. Batch \texttt{B0175} contains, in its directory \texttt{batches/B0175/B0080}, unchanged
copies of those files of batch \texttt{B0080} of \cite{clarelab2026math} on which its proofs depend;
a path such as \texttt{B0080/Statements/Main.lean} denotes the file
\path{batches/B0175/B0080/Statements/Main.lean} at the same commit, and the names in it are relative
to the namespace \texttt{B0080}. In its directory \texttt{batches/B0175/vendor} the batch contains 101
files of three Lean libraries of other authors, as in \texttt{batches/B0080/vendor}: 57 files of
the library \texttt{GroupApproximation} of SauersML/group-approximation at commit \texttt{b4cbab68}
(Apache License~2.0), and
26 files of the library \texttt{Shared} and 18 files of the library \texttt{Lueck} of
anthropics/crypto-notes at commit \texttt{a9d52cd5} (MIT License or CC0~1.0), converted to Lean
modules, with some proofs adjusted, one theorem of \path{Shared/Algebra/Groups/Index.lean}
renamed and two removed whose names Mathlib now declares, and, as the file
\path{batches/B0175/NOTICE} states, no statement changed; a path such as \texttt{vendor/Lueck/Lueck/Groups/Walks.lean} denotes
the file \path{batches/B0175/vendor/Lueck/Lueck/Groups/Walks.lean} at the same commit, and the
names in it are relative to the namespace in which they are declared. A path such as
\texttt{P0061/Theorems.lean} denotes the file \path{papers/P0061/lean/P0061/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0061}; that Lake project
requires Mathlib and batch \texttt{B0175} only. A declaration marked private is a private
declaration of the file named with it.

\input{leanmap}

\end{document}